\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,array}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,urlcolor=MidnightBlue,citecolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Exact Sumsets of Primitive Quadratic Norms},pdfauthor={Roy van Rijn}}
\usepackage{enumitem,verbatim}
\setlist{nosep}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}\newcommand{\F}{\mathbb F}\newcommand{\C}{\mathbb C}
\newcommand{\OO}{\mathcal O}\renewcommand{\AA}{\mathcal A}\newcommand{\PP}{\mathcal P}
\newcommand{\NN}{\mathcal N}

\newcommand{\nrd}{\operatorname{nrd}}\newcommand{\PGL}{\operatorname{PGL}}
\title{Exact Sumsets of Primitive Quadratic Norms}
\author{Roy van Rijn}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We determine the exact binary sumsets of primitive quadratic norm values
at discriminants $-3,-7,-8,-11$.  The local congruence conditions are
sufficient in three cases; at discriminant $-7$ the complete additional
exception set is $\{7,77,203\}$.  Stronger split-prime core identities
separate the ramified dilations.  The proofs combine quaternionic norm
shells, precisely normalized classical Hecke bounds, and dyadic and
ramified local filters.  Explicit infinite estimates, rational interval
certificates, complete finite sumset scans and multiplicative descent
cover every positive target.  We supply standalone verification code
and explain the finite reductions that make the certificates complete.
All sumsets concern numerical values, without coordinate multiplicities.
\end{abstract}

\section{Exact binary sumsets}

Which integers are sums of two primitive values of a quadratic norm?
We determine the complete sumsets in four class-number-one cases,
including every small exception and a proof covering every remaining
target.

The companion paper \cite{pointwisecompanion} develops broader pointwise
correlation asymptotics. The exact classifications here have their own
classical proof route and do not depend on that paper.

For a negative discriminant $d$, put
\[
 P_d=\{Q_d(x,y)>0:x,y\in\Z,\ \gcd(x,y)=1\},\qquad
 \begin{array}{c|c}
 d&Q_d(x,y)\\\hline
 -3&x^2-xy+y^2\\
 -7&x^2+xy+2y^2\\
 -8&x^2+2y^2\\
 -11&x^2+xy+3y^2.
 \end{array}
\]
Zero coordinates and both signs are allowed.  Each summand is a positive
numerical value; different coordinate representations do not create
new summands.

\begin{theorem}\label{thm:exact-overview}
The exact binary sumsets are
\[
\begin{array}{c|l}
 d&P_d+P_d\\\hline
 -3&\{N\ge2:N\text{ even},\ N\not\equiv0,12\pmod{18}\},\\
 -7&\{N\ge2:49\nmid N\}\setminus\{7,77,203\},\\
 -8&\{N\ge2:16\nmid N\},\\
 -11&\{N\ge2:N\text{ even},\ 121\nmid N\}.
\end{array}
\]
\end{theorem}

For the Eisenstein row, let
\[
 \AA=\{n\ge1:p\mid n\Longrightarrow p\equiv1\pmod3\}.
\]
Here \(1\in\AA\). Proposition~\ref{prop:primitive-classification} proves
\[
                    P_{-3}=\AA\sqcup(3\!\cdot\!\AA).
\]
An inert prime cannot divide a primitive norm, while the ramified
prime occurs at most once; conversely the split-prime core and its
ramified dilation have primitive witnesses. The same reduction in
the other three rings explains why we prove stronger core sumset
identities before restoring ramified factors.

Our method adapts the quaternionic norm-shell and torus-normalizer
argument used for the Gaussian restricted-prime theorem of Howe,
Huffman, Kohlmeyer and Kruer \cite[Theorem~1.1]{Euler}.  A quaternion
shell produces many candidate pairs of binary norms.  The Hecke
spectrum bounds the fraction spoiled by each forbidden prime.
Exact dyadic and ramified filters keep the total fraction below one.
The spectral input is classical Jacquet--Langlands and the weight-two
Ramanujan bound; Section~\ref{sec:exact-hecke} states its normalization.
The applications require different local quotients, including all ideal
classes and inverse-unit mass at discriminant eleven.

Explicit estimates settle an infinite range; rational interval
certificates meet complete finite scans, and multiplicative descent
exhausts the targets. Appendix~\ref{app:verifier} explains the exact
programs and completeness arguments.
Table~\ref{tab:exact-coverage} records these joins. Here \(C_d\) is
the core defined in its section, \(n\) is a reduced target, and
\(m\) at \(-8\) is an odd inert-supported core. Each interval
certificate covers every target of the indicated reduced families in its interval.

\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.13}
\caption{Coverage of the exact classifications.  All finite scans include
only the locally eligible targets of the indicated families.}
\label{tab:exact-coverage}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.045\linewidth}>{\raggedright\arraybackslash}p{.17\linewidth}>{\raggedright\arraybackslash}p{.255\linewidth}>{\raggedright\arraybackslash}p{.225\linewidth}>{\raggedright\arraybackslash}p{.24\linewidth}@{}}
\toprule
$d$&Complete finite scan&Rational interval bridge&Infinite estimate&Descent and dilation\\
\midrule
$-3$&$N<10^8$: $\AA+\AA$ and $\AA+3\!\cdot\!\AA$.
&No interval bridge needed.
&Reduced $n\ge10^8$, in both admissible classes modulo six.
&Remove all split-prime factors, then scale back; use $P_{-3}=\AA\sqcup3\!\cdot\!\AA$.\\[3pt]
$-7$&$N\le2^{24}$: $C_7+C_7$ and $P_7+P_7$, with their listed exceptions.
&$257$ intervals on $[2^{24},2^{37})$; $17$ on $[2^{37},2^{54})$, for inert-supported targets and split primes.
&The same reduced families for $n\ge2^{54}$.
&Remove split factors; patch quotients $11,29$.  Ramified dilation by seven gives the primitive exceptions.\\[3pt]
$-8$&$N\le2^{27}$: $C_8+C_8$ and $C_8+2C_8$.
&$107$ intervals: $m\in[2^{27},2^{60})$ for mixed sums, $[2^{26},2^{60})$ at $2m$, and $[2^{20},2^{60})$ at $4m$.
&Inert cores $m\ge2^{60}$; the mixed prime boundary holds for primes $N\ge2^{22}$.
&Remove split factors; the remaining targets are $m,2m,4m$.  Use $P_{-8}=C_8\sqcup2C_8$.\\[3pt]
$-11$&$N\le2^{25}$: $C_{11}+C_{11}$.
&$35$ intervals on $[2^{25},2^{60})$, for even inert-supported targets prime to eleven.
&The same reduced family for $n\ge2^{60}$.
&Remove split factors; ramified dilation by eleven gives $P_{-11}+P_{-11}$.\\
\bottomrule
\end{tabular}
\end{table}

Section~\ref{sec:eisenstein} proves the two Eisenstein core identities;
Sections~\ref{sec:minus7}--\ref{sec:minus11} treat the other discriminants.

\section{The quaternionic Hecke estimate}\label{sec:exact-hecke}

The large-target arguments below use the same classical spectral input.
We state it once, allowing the fixed dyadic level needed for discriminant
$-8$.  The arithmetic sections identify their finite quotients, their
character components and their shell normalizations separately.

Let $B$ be a definite quaternion algebra over $\Q$, and write
$H=PB^\times$.  Let $U\subset H(\mathbb A_f)$ be an open compact
subgroup obtained from order units and congruence kernels.  Equip the
finite space
\[
 X=H(\Q)\backslash H(\mathbb A_f)/U
\]
with its invariant probability measure.  Before imposing a fine level,
the mass of a locally principal ideal class is proportional to the
reciprocal of the size of its projective unit group.  If the fine
stabilizers are trivial, this is uniform counting measure on fine
points, whose pushforward is the stated class measure.  It is essential
to retain every ideal class.

For an integer $m$ prime to the discriminant of $B$ and to the
nonmaximal or auxiliary level primes, let $T_m$ be the all-integral-ideal
Hecke operator, with maximal local level at every prime dividing $m$.
This includes imprimitive ideals.  Its constant eigenvalue is
$\sigma(m)$, and its local recurrence is
\[
 T_{\ell^{a+2}}=T_\ell T_{\ell^{a+1}}-\ell T_{\ell^a}.
\]
These conventions are those of
\cite[Propositions~41.3.1 and~41.3.6]{Voight}.

\begin{lemma}\label{lem:hecke-transfer}
The operators $T_m$ are commuting and self-adjoint for the invariant
measure.  On the orthogonal complement of all global reduced-norm
characters occurring in $L^2(X)$,
\[
                         \|T_m\|\le\tau(m)\sqrt m.
\]
More precisely, every simultaneous eigenvector in that complement has
unramified roots $\sqrt\ell\,u_\ell,\sqrt\ell\,v_\ell$ with
$|u_\ell|=|v_\ell|=1$ and $u_\ell v_\ell=1$.  Fixed operators at level
primes are not covered by this unramified assertion.
\end{lemma}

\begin{proof}
First, reversing an ideal flag gives the adjoint.  If $J\subset I$
has relative reduced norm $m$, elementary divisors at its split index
primes give $mI\subset J$.  The reversal
\[
                  (J\subset I)\longmapsto(mI\subset J)
\]
is an involution up to central scaling.  At auxiliary primes $m$ is a
unit and the local ideals are equal, so their markings transfer through
that equality; identifying $mI$ with $I$ changes the marking only by a
projectively trivial scalar.  Thus the reverse marked correspondence
has the same kernel.  On fine quotients it is symmetric, and on coarse
quotients its pushforward is symmetric for inverse-unit mass.  The
usual relatively prime ideal composition gives commutativity and the
displayed recurrence.

We specify the automorphic input and its hypotheses.  Decompose the
automorphic functions on this definite quotient, with trivial infinite
type, into irreducible constituents.  A finite-dimensional irreducible
smooth representation of $\mathrm{GL}_2(\Q_\ell)$ is a determinant
character.  Indeed its kernel is open, after intersecting the open
stabilizers of a basis; conjugation of elementary unipotents by diagonal
matrices and normality show that this kernel contains
$\mathrm{SL}_2(\Q_\ell)$.

If a constituent is a character at one split finite place $\ell$,
strong approximation for $B^1$, away from $\{\infty,\ell\}$, shows
that it is a global norm character.  To make the implication explicit,
for an automorphic function $f$, a finite adele $x$ and
$h\in B^1(\mathbb A_f)$, approximate $xhx^{-1}$ outside $\ell$ by
$\gamma\in B^1(\Q)$, sufficiently closely for the right stabilizers
of $f$.  Outside $\ell$, the points $xh$ and $\gamma x$ then have
the same value; at $\ell$ the discrepancy lies in the local norm-one
group, which acts trivially.  Left rational invariance gives
$f(xh)=f(x)$.  Thus the constituent factors through reduced norm.
The strong approximation hypothesis is satisfied because $B^1$ is
split and noncompact at $\ell$
\cite[Main Theorem~28.5.3]{Voight}.

After removing the global norm characters, every split local factor is
infinite dimensional.  Global Jacquet--Langlands therefore transfers
each remaining constituent to a cuspidal representation of
$\mathrm{GL}_2$ \cite[Theorem~14.4]{JL}.  Its trivial infinite type
transfers to weight two \cite[Section~5, Proposition~5.20]{JL}.
At each $\ell\mid m$ the quaternion algebra is split and the level
is maximal, so transfer preserves the unramified eigenvalues.  Fixed
levels elsewhere, including a nonmaximal dyadic level, do not change
this assertion.

The weight-two roots have absolute value $\sqrt\ell$: combine the
Frobenius--Hecke relation and purity in
\cite[Theorems~4.9 and~5.1]{DeligneModular} with
\cite[Theorem~1.6]{DeligneWeil}.  The central character is trivial,
so the normalized roots have product one.  The all-ideal eigenvalue
at $\ell^a$ is
\[
 \ell^{a/2}\sum_{j=0}^a u_\ell^jv_\ell^{a-j},
\]
whose absolute value is at most $(a+1)\ell^{a/2}$.
Multiplicativity and simultaneous self-adjointness give the claimed
operator norm.
\end{proof}

\section{The Eisenstein proof}\label{sec:eisenstein}
\subsection{Arithmetic preliminaries and split-prime cores}
Let $Q(x,y)=x^2-xy+y^2$, $\omega^2+\omega+1=0$ and
$R=\Z[\omega]$.  Thus $Q(x,y)=N(x+y\omega)$.  We use the
semigroup $\AA$ defined above and write $\NN=P_{-3}$.
Every member of $\AA$ is $1\bmod6$.  The ramified dilation
$3\!\cdot\!\AA=\{3a:a\in\AA\}$ has residue $3\bmod6$.

The elementary norm-value identity separates the two binary problems.
Its proof uses only prime splitting and unique factorization.

\begin{proposition}\label{prop:primitive-classification}
The primitive Eisenstein norms are exactly
\[
\NN=\AA\sqcup(3\!\cdot\!\AA).
\]
\end{proposition}
\begin{proof}
If an inert prime $p$ divides $Q(x,y)$, it divides both coordinates,
since $R/pR$ is a field, including when $p=2$. Also $9\mid Q(x,y)$ forces $3\mid x,y$.
Indeed, $3\mid Q(x,y)$ gives $x+y\equiv0\pmod3$; writing
$y=-x+3t$ gives
\[
Q(x,y)=3(x^2-3xt+3t^2).
\]
Divisibility by $9$ now forces $3\mid x$, and hence $3\mid y$.
Thus a primitive norm has no inert prime factor and contains at most
one factor $3$. It belongs to the stated union.

Conversely, the triangular Eisenstein lattice has covering radius
$1/\sqrt3$, so rounding gives a remainder of norm at most $1/3<1$.
Thus $R=\Z[\omega]$ is norm Euclidean and is a unique factorization
domain. For a rational
prime $q\equiv1\pmod3$, choose a nontrivial cube root
$t\in\F_q^\times$. The ideal $(q,\omega-t)$ has quotient $\F_q$;
its principal generator $\pi_q$ therefore has norm $q$. The two distinct
roots $t,t^{-1}$ yield conjugate, nonassociate factors. Thus
$q=\pi_q\bar\pi_q$, up to a unit.
For $a=\prod q^{e_q}\in\AA$, choose one factor $\pi_q$ at each $q$ and
put $z=\prod\pi_q^{e_q}$. Then $N(z)=a$. The element
$(1-\omega)z$ has norm $3a$. Neither element is divisible by a rational
prime: a split rational prime would require both conjugate factors,
an inert prime cannot divide its norm, and $3$ is associated to
$(1-\omega)^2$, whereas at most one factor $1-\omega$ was used.
Their coordinates in the integral basis $1,\omega$ are therefore
coprime. Finally, the two sets are disjoint, since elements of $\AA$
are prime to $3$.
\end{proof}

\begin{theorem}\label{thm:main}
One has
\[
 \AA+\AA=\{n>0:n\equiv2\pmod6\},\qquad
 \AA+(3\!\cdot\!\AA)=\{n>0:n\equiv4\pmod6\}.
\]
\end{theorem}

\paragraph{A reduction that helps both problems.}
Put $\PP=\{p\text{ prime}:p\equiv2\pmod3\}$. For either admissible residue
class, write $n=gn_0$, where $g\in\AA$ contains every prime-power factor
of $n$ with prime $1$ modulo $3$. Since $g\equiv1\pmod6$, the target
$n_0$ has the same residue as $n$. A decomposition of either type for
$n_0$ scales by $g$ to the corresponding decomposition of $n$.
We can therefore concentrate on
\begin{equation}\label{eq:reduced}
n\equiv2\text{ or }4\pmod6,\qquad
p\mid n\Longrightarrow p\in\PP.
\end{equation}
This reduction will matter in the divisor estimates and in the exact
calculation at $3$. The finite certificates cover all targets in their
respective ranges, so they need no reduction.

\subsection{Counting with Eisenstein norms}\label{sec:norm}
We begin by finding plenty of candidate pairs. A quaternion packages two
Eisenstein norms into one multiplicative norm, which lets us count the
representations exactly. This count is the supply of pairs from which we
will remove the bad ones.

For positive integers, write $\sigma(n)=\sum_{d\mid n}d$ and
$\tau(n)=\sum_{d\mid n}1$. A term $\sigma(n/4)$ is interpreted as zero
when $4\nmid n$. Let $\omega^2+\omega+1=0$, $R=\Z[\omega]$, and
\[
Q(x,y)=x^2-xy+y^2=N_{\Q(\omega)/\Q}(x+y\omega).
\]
For instance, $Q(3,1)=7$ and $Q(4,1)=13$, so $20$ is represented by
$Q(x,y)+Q(u,v)$ with both norms already in $\AA$.

Consider the definite quaternion algebra and order
\[
B=\Q(\omega)\oplus\Q(\omega)j,\qquad
j^2=-1,\quad jz=\bar z j,\qquad \OO=R\oplus Rj.
\]
Its reduced norm is
\[
\nrd(z+w j)=N(z)+N(w).
\]
In the basis $1,\omega,j,\omega j$, the trace pairing has determinant $-9$.
Consequently $\OO$ has reduced discriminant $3$. Definiteness and the parity
of the ramification set imply that the algebra discriminant is $3$, so
$\OO$ is maximal.

Every complex number is within squared distance $1/3$ of an Eisenstein
integer: the equilateral triangles in the lattice have circumradius
$1/\sqrt3$. Rounding the two complex coordinates independently gives
\[
\forall x\in B\otimes\mathbb R\quad\exists q\in\OO:
\quad\nrd(x-q)\le2/3<1.
\]
The one-coordinate rounding bound also makes $R$ norm Euclidean, hence
a unique factorization domain. The two-coordinate bound makes $\OO$
norm Euclidean on either side. In a nonzero integral right
ideal, choose $\alpha$ of least positive norm and divide each $\beta$ by
$\alpha$ on the left. A nonzero remainder would have smaller norm, so the
ideal is $\alpha\OO$. Fractional ideals reduce to this case by scaling;
the right ideal class number is one.

The units are precisely $R^\times\cup R^\times j$, and there are twelve.
For $3\nmid n$ let
\[
\mathcal Q_n=\{\alpha\in\OO:\nrd(\alpha)=n\},\qquad r(n)=|\mathcal Q_n|.
\]
At a prime $\ell\mid n$ the order is locally $M_2(\Z_\ell)$. There are
$1+\ell+\cdots+\ell^e$ integral right ideals of reduced norm $\ell^e$,
by the index-$\ell^e$ sublattice count in $\Z_\ell^2$. Multiplication of
the local counts and principality give $\sigma(n)$ right ideals of norm
$n$, each with twelve generators of that norm. Hence
\begin{equation}\label{eq:count}
r(n)=12\sigma(n)\qquad(3\nmid n).
\end{equation}
This is the usual all-integral-ideal normalization of a Brandt operator;
see \cite[Proposition 41.3.1]{Voight}.

For $n\equiv2\pmod3$, both component norms in every representation
$n=Q(x,y)+Q(u,v)$ are $1\pmod3$, because
$Q(x,y)\equiv(x+y)^2\pmod3$ is either $0$ or $1$. In particular both
summands are positive and neither is divisible by $3$.

\subsection{Keeping the unwanted primes out}\label{sec:spectral}
A norm representation is only a candidate. A prime $p\equiv2\pmod3$
can occur to even exponent in an Eisenstein norm, and that already keeps
the value out of $\AA$. The useful feature is that divisibility of the
norm forces divisibility of both coordinates.

For $p\in\PP$, the quotient $R/pR$ is a field, including when $p=2$.
Therefore
\begin{equation}\label{eq:anisotropic}
p\mid Q(x,y)\quad\Longleftrightarrow\quad p\mid x\text{ and }p\mid y.
\end{equation}
We first establish the unfiltered Hecke estimate. Section~\ref{sec:odd-ramified}
will impose oddness and derive the local bounds used in the sieve.

\subsubsection{The finite quotient and its Hecke operator}
Fix an odd $p\in\PP$, so $p\ge5$, and first suppose $p\nmid n$.
Reduction gives $\OO/p\OO\simeq M_2(\F_p)$, with norm equal to determinant.
Write
\[
G_p=\PGL_2(\F_p),\quad \Gamma_p=\rho_p(\OO^\times),\quad
Y_p=\Gamma_p\backslash G_p.
\]
Only $\pm1$ among the units reduce to scalars, so
$|\Gamma_p|=6$ and $|Y_p|=p(p^2-1)/6$. Equip $\C[Y_p]$ with counting
measure and define
\begin{equation}\label{eq:hecke}
(T_nf)(\Gamma_p g)=\frac1{12}\sum_{\alpha\in\mathcal Q_n}
f(\Gamma_p\rho_p(\alpha)g).
\end{equation}
Right multiplication by a unit permutes $\mathcal Q_n$, proving that this
is well-defined. It commutes with the right $G_p$ action. Conjugation
preserves $\mathcal Q_n$ and is projective inversion, so $T_n$ is
self-adjoint. Also $T_n1=\sigma(n)1$.

The determinant character
$\chi_p(\Gamma_p g)=(\det(g)/p)$ is well-defined, because the units have
norm one and scalar matrices have square determinant. Directly,
$T_n\chi_p=(n/p)\sigma(n)\chi_p$.

\subsubsection{The spectral bound}
This is the main imported ingredient. It turns the large supply of norm
representations into control of their distribution modulo a prime. The
normalization matters, so we identify the concrete operator before using
Jacquet--Langlands and the weight-two Ramanujan bound.

There are three things to check: the finite operator must be the stated
Hecke correspondence, the two large character components must be removed,
and the remaining spectrum must transfer to weight two. The proof below
checks these points in that order. Readers following the arithmetic first
can use the bound and continue with the normalizer average in the next
subsubsection.

\begin{lemma}\label{lem:spectral}
On $\{1,\chi_p\}^\perp\subset\C[Y_p]$, the operator $T_n$ has norm at most
$\tau(n)\sqrt n$, provided $(n,3p)=1$.
\end{lemma}
\begin{proof}
Class number one identifies the adelic quotient at the reduction kernel
with $\Gamma_p\backslash G_p$.  Indeed an adelic ideal principalizes;
and a rational projective element in all local order-unit groups can
be rescaled by a rational scalar to an order unit, since the local
valuations of its norm are even.  Its invariant measure is counting
measure up to normalization.

The all-integral-ideal correspondence divides the principal shell by
twelve units.  Principalization acts by $\rho_p(\alpha^{-1})$;
projectively this equals $\rho_p(\bar\alpha)$, and conjugation
permutes the shell.  Thus its operator is exactly \eqref{eq:hecke},
including the prime-power normalization.  Every global norm character
restricts to a character of $G_p$.  A character of
$\mathrm{GL}_2(\F_p)$ kills elementary unipotents and hence factors
through determinant; descent to $\mathrm{PGL}_2$ leaves only the
trivial and quadratic determinant characters.  Both have been
identified above.  Removing them, Lemma~\ref{lem:hecke-transfer}
therefore applies for $(n,3p)=1$ and gives the asserted bound.
\end{proof}

\subsubsection{Torus-normalizer averaging}
The image $C_p=(R/pR)^\times/\F_p^\times$ is a nonsplit torus. Its
normalizer is $K_p=C_p\cup C_p\rho_p(j)$, of order $2(p+1)$.
All twelve order units lie in $R^\times\cup R^\times j$, so
$\Gamma_p\subset K_p$. Put
\[
O_p=\Gamma_p\backslash K_p\subset Y_p,\qquad f_p=1_{O_p},\qquad
\mu_p=\frac{|O_p|}{|Y_p|}=\frac2{p(p-1)}.
\]
An invertible quaternion has one of its two Eisenstein components zero
modulo $p$ exactly when its projective reduction lies in $K_p$.
Let $b_p(n)$ count the unfiltered representations spoiled by $p$. Consequently
\[
b_p(n)=12(T_nf_p)(\Gamma_p).
\]
Both $f_p$ and $T_nf_p$ are right-$K_p$ invariant. Therefore
\[
(T_nf_p)(\Gamma_p)=\frac{\langle f_p,T_nf_p\rangle}{|O_p|}.
\]
The norm map $\F_{p^2}^\times\to\F_p^\times$ is onto, so $O_p$ has
equally many determinant-square and determinant-nonsquare points.
Thus $f_p-\mu_p1$ is orthogonal to both $1$ and $\chi_p$, and has
squared norm $|O_p|(1-\mu_p)$. The spectral lemma gives
\begin{equation}\label{eq:local}
\frac{b_p(n)}{r(n)}
\le\frac2{p(p-1)}+
\frac{\tau(n)\sqrt n}{\sigma(n)}
\left(1-\frac2{p(p-1)}\right).
\end{equation}

\subsection{An odd-component filter and the mixed case}\label{sec:odd-ramified}
The prime $2$ need not take a share of the error budget. We can remove
its obstruction exactly by keeping only odd norm components. This helps
both binary problems and leaves room for the extra condition at $3$ in
the mixed case.

Throughout this subsection, $n$ is even and $3\nmid n$. Write $n=2^e m$
with $e\ge1$ and $m$ odd, and put
\[
S(n)=\sigma(n)-\sigma(n/4),
\]
where a term with nonintegral argument is zero. Let $\mathcal Q_n^o$
consist of the representations in $\mathcal Q_n$ for which both
Eisenstein component norms are odd.

\subsubsection{Selecting odd components}
Since $2$ is inert in $\Z[\omega]$, an even component norm has both
coordinates even. The two component norms of an even target have the
same parity. Thus the representations excluded from $\mathcal Q_n^o$
are exactly the scalar multiples $2\alpha$, with
$\alpha\in\mathcal Q_{n/4}$. Consequently
\begin{equation}\label{eq:odd-count}
R_o(n):=|\mathcal Q_n^o|=12S(n),\qquad
S(n)=3\cdot2^{e-1}\sigma(m)\ge\frac32n.
\end{equation}
Both retained norms are positive, since zero is even.

For an odd inert prime $p$, let $b_p^o(n)$ count the retained
representations in which $p$ divides either component norm. When $p\mid n$,
all four coordinates are divisible by $p$ whenever one component norm is.
Scaling by $p$ preserves oddness. Therefore
\[
b_p^o(n)=0\quad(p^2\nmid n),\qquad
b_p^o(n)=12S(n/p^2)\quad(p^2\mid n),
\]
and the usual local divisor-sum calculation gives
\begin{equation}\label{eq:odd-dividing}
\frac{b_p^o(n)}{R_o(n)}<\frac1{p^2}.
\end{equation}

\subsubsection{The odd-component spectral estimate}
Fix an odd inert prime $p\nmid n$, and use the quotient $Y_p$ and
operators $T_u$ of Section~\ref{sec:spectral}. At this odd prime, the
scalar $2$ reduces projectively to the identity. Thus
\[
D_n:=T_n-T_{n/4}
\]
is exactly the operator obtained by retaining only $\mathcal Q_n^o$;
again the second term is zero when $4\nmid n$. Its constant eigenvalue
is $S(n)$, and its determinant-character eigenvalue is
$(n/p)S(n)$, since $4$ is a square modulo $p$.

On the orthogonal complement of these two characters, consider a
simultaneous cuspidal eigenvector. At $2$, write the normalized Satake
roots as $u,v$, with $|u|=|v|=1$ and $uv=1$. The last identity follows
from the trivial central character of the projective quotient. The
all-ideal eigenvalue at $2^e$, minus the eigenvalue at $2^{e-2}$, is
\[
2^{e/2}\left(u^e+v^e+
\frac12\sum_{s=1}^{e-1}u^s v^{e-s}\right).
\]
For $e=1$ the sum is empty. To obtain this expression, use $uv=1$ to
identify the terms from $2^{e-2}$ with the interior terms from $2^e$;
the former have an additional factor $1/2$. Its absolute value is at most $((e+3)/2)2^{e/2}$. Multiplicativity and
Lemma~\ref{lem:spectral} at the odd factors of $m$ now give
\begin{equation}\label{eq:odd-operator}
\|D_n\|_{\{1,\chi_p\}^\perp}
\le\frac{e+3}{2}\tau(m)\sqrt n.
\end{equation}
This estimate uses cancellation before taking absolute values.

Suppose further that $n$ is reduced, so every prime factor lies in
$\PP$. The ratio of the right side of \eqref{eq:odd-operator} to $S(n)$ is
\[
n^{-3/10} H(e)\prod_{q^a\Vert m}F_q(a),\qquad
H(e)=\frac{e+3}{3\,2^{e/5}},\qquad
F_q(a)=\frac{(a+1)q^{4a/5}}{1+q+\cdots+q^a}.
\]
The ratio $H(e+1)/H(e)$ decreases with $e$, and exact fifth-power
comparisons show that $H(e)$ attains its maximum for $e\ge1$ at $e=4$.
For $q\ge32$, one has $F_q(a)\le(a+1)q^{-a/5}\le1$.
For the remaining odd inert primes, successive ratios are bounded by
$((a+2)/(a+1))q^{-1/5}$. Once this upper bound is at most one it remains
so. Checking the preceding exponents gives
\[
\begin{array}{c|rrrrr}
q&5&11&17&23&29\\
\text{maximizing exponent}&2&1&1&1&0.
\end{array}
\]
The product of the fifth powers of these maxima, including $H(4)^5$, is
\[
\frac{2246611641466280158984375}{52336356030243694706688}
<\frac{59049}{1024}=\left(\frac94\right)^5.
\]
Thus the ratio in question is less than $(9/4)n^{-3/10}$.

The normalizer-orbit averaging argument of Section~\ref{sec:spectral}
applies to $D_n$ with degree $S(n)$. Its orbit indicator has the same
orthogonality to both character constituents. Therefore
\begin{equation}\label{eq:odd-local}
\frac{b_p^o(n)}{R_o(n)}
\le\frac{2}{p(p-1)}+\frac94n^{-3/10}.
\end{equation}
When $p\mid n$, \eqref{eq:odd-dividing} is already smaller than the first
term, so \eqref{eq:odd-local} holds for every odd inert prime.

\subsubsection{A six-point quotient at the ramified prime}
For $\AA+\AA$, a target $2$ modulo $3$ forces both component norms
to be $1$ modulo $3$. The mixed target is $1$ modulo $3$, so exactly one
component norm is divisible by $3$. To make it $3b$ with $b\in\AA$,
we must keep its exponent of $3$ equal to one. We are left with a concrete
task: count the representations with a component norm divisible by $9$.
A six-point quotient gives that count exactly, without another spectral
estimate. Put
\[
\overline R=R/3R,\qquad
G_3=(\OO/3\OO)^\times/\F_3^\times,\qquad
\Gamma_3=\operatorname{image}(\OO^\times),\qquad
Y_3=\Gamma_3\backslash G_3.
\]
For $z=x+y\omega$ one has $N(z)\equiv(x+y)^2\pmod3$. Among the $81$
residue quaternions $z+w j$, exactly nine have norm zero: both of the
corresponding coordinate sums vanish. The other $72$ are units, since
quaternionic conjugation supplies their inverses after dividing by norm.
Hence $|G_3|=36$. Only $\pm1$ of the twelve order units become scalars,
so $|\Gamma_3|=6$ and $|Y_3|=6$.

The norm modulo $3$ is well-defined projectively and is one on
$\Gamma_3$. Each norm class $Y_3^+$ and $Y_3^-$ has three points.
Indeed, norm one occurs when exactly one of the two coordinate sums is
nonzero, and norm two when both are nonzero; each condition describes
$36$ unit quaternions before projectivizing.

The six units of $\overline R$ are exactly the reductions of
$\pm1,\pm\omega,\pm\omega^2$. Every point of $Y_3^-$ may therefore be
represented by $1+t j$, with $t\in\overline R^\times$: first normalize
its first component by a left Eisenstein unit. Left multiplication by
$j$, followed by the same normalization, sends $t$ to $-t$, because
$t\bar t=1$. Left multiplication by an Eisenstein unit leaves the
normalized ratio unchanged. These exhaust all order units, so the three
left cosets are exactly
\[
\Gamma_3(1+j),\qquad
\Gamma_3(1+\omega j),\qquad
\Gamma_3(1+\omega^2j).
\]
Right multiplication by $\omega$, followed by left normalization, sends
$t$ to $t\omega$ and cycles these three points. Thus the right
$\Gamma_3$-action is transitive on $Y_3^-$.

The same ideal-class argument as in Lemma~\ref{lem:spectral} realizes
$Y_3$ as an adelic quotient, now taking the kernel of reduction
$\OO_3^\times\to G_3$ at $3$ and maximal-order units elsewhere.
For $3\nmid u$, its all-ideal Hecke operator is still
\[
(T_uf)(\Gamma_3 g)=\frac1{12}\sum_{\alpha\in\mathcal Q_u}
 f(\Gamma_3\rho_3(\alpha)g),
\]
with degree $\sigma(u)$, counting measure, self-adjointness and the
prime-power recurrence already established.

For an inert prime $\ell$, $T_\ell$ interchanges the two norm classes.
Its value on the base-point indicator is constant on the opposite
three-point class, by the transitive right $\Gamma_3$-action just proved.
Self-adjointness and degree $\ell+1$ make that value $(\ell+1)/3$.
Equivariance under $G_3$ transports this conclusion to every point. Thus,
with the two norm classes ordered first,
\[
T_\ell=\frac{\ell+1}{3}
\begin{pmatrix}0&J_3\\J_3&0\end{pmatrix},
\]
where $J_3$ is the $3$ by $3$ all-ones matrix.
It has eigenvalues $\ell+1$ and $-(\ell+1)$ on the constant and norm-sign
characters, and acts as zero on the four-dimensional space $W$ of
functions with sum zero on each norm class.

The all-ideal recurrence shows that the scalar on $W$ at $\ell^a$ is
zero for odd $a$ and $(-\ell)^{a/2}$ for even $a$. For a reduced target
$n$, multiplicativity gives
\[
\lambda_n=
\begin{cases}
0,&n\text{ is not a square},\\
(-1)^{\Omega(n)/2}\sqrt n,&n\text{ is a square},
\end{cases}
\]
where $\Omega$ counts prime factors with multiplicity.

\subsubsection{The exact count and its odd-component bound}
For the unfiltered identity, allow any positive reduced target
$n\equiv1\pmod3$, without an evenness requirement. If
$9\mid Q(x,y)$, then $y=-x+3t$ for some integer $t$, and
$Q(x,y)\equiv3x^2\pmod9$. Thus $3\mid x,y$; the converse is immediate.
A component norm is divisible by $9$ exactly when that component is zero
modulo $3R$. Since $3\nmid n$, the other component is a unit of
$\overline R$. Its reduction is an Eisenstein unit, so the projective
reduction of the quaternion lies in $\Gamma_3$. The converse also holds.

Let $\delta$ be the indicator of the base point $\Gamma_3\in Y_3^+$,
and let $B_3(n)$ count the unfiltered representations with a component
norm divisible by $9$. Then
\[
B_3(n)=12(T_n\delta)(\Gamma_3).
\]
The projection of $\delta$ onto the constant and norm-sign characters
has diagonal value $1/3$, and the projection onto $W$ has diagonal
value $2/3$. Since $n\equiv1\pmod3$, both characters have eigenvalue
$\sigma(n)$. It follows that
\begin{equation}\label{eq:ramified-exact}
B_3(n)=4\sigma(n)+8\lambda_n.
\end{equation}

Return now to even $n=2^e m$. Let $B_3^o(n)$ count the same obstruction
among the retained odd-component representations. Scaling by $2$ preserves divisibility of either norm by
$9$, so $B_3^o(n)=B_3(n)-B_3(n/4)$, with the second term omitted
when $4\nmid n$. The unfiltered formula applies even when $n/4$ is odd.
If $n$ is not a square, both
$\lambda$ terms vanish. If $n$ is a square, then $e\ge2$ and
$\lambda_{n/4}=-\lambda_n/2$. Therefore
\[
B_3^o(n)=4S(n)+12\lambda_n,
\]
with the last term interpreted as zero for nonsquares. Dividing by
\eqref{eq:odd-count} gives
\begin{equation}\label{eq:ramified-odd-bound}
\frac{B_3^o(n)}{R_o(n)}
=\frac13+\frac{\lambda_n}{S(n)}
\le\frac13+\frac{2}{3\sqrt n}.
\end{equation}

\subsection{Putting numbers on the estimates}\label{sec:elementary}
Norm multiplicities bound the large-prime losses; residue counts bound
the small-prime losses.

Define
\[
M(n)=\max_{1\le u\le n}\prod_{\substack{q^e\Vert u\\q\equiv1\ (3)}}(e+1).
\]
Unique factorization in $R$ shows that a positive integer $u$ has either
no Eisenstein norm representations or exactly
$6\prod_{q\equiv1\ (3)}(e_q+1)$ of them. Inert prime exponents must
be even, and the ramified prime contributes no choice. In particular
the count is at most $6M(n)$ for $u\le n$.

\begin{lemma}\label{lem:divisor}
For every positive integer $n$, one has $M(n)\le(15/8)n^{1/5}$.
\end{lemma}
\begin{proof}
The relevant local factors are $G_q(a)=(a+1)q^{-a/5}$ for split primes
$q\equiv1\pmod3$. For $q\ge32$, the inequality $a+1\le2^a$ gives
$G_q(a)\le1$. The successive ratio
$(a+2)/((a+1)q^{1/5})$ decreases with $a$, so each maximum is found by
checking up to the first $E$ with $(E+2)^5\le q(E+1)^5$.
For $q=7,13,19,31$, the maximizing exponents are $2,1,1,1$.
The product of the fifth powers of these maxima is
\[
\frac{7962624}{375193}<\left(\frac{15}{8}\right)^5.
\]
Multiplication over prime factors of each $u\le n$ proves the bound.
\end{proof}

\begin{lemma}\label{lem:lattice}
The number of nonzero Eisenstein integers of norm at most $t$ is at most
$6\lfloor t\rfloor\le6t$ for $t\ge0$.
\end{lemma}
\begin{proof}
Each orbit of the six units has a unique representative $x+y\omega$ with
$x\ge1$ and $0\le y<x$. Give this representative the label
$L=x(x-1)/2+y+1$. Labels are distinct positive integers. For $x\ge2$,
\[
L\le x(x+1)/2\le3x^2/4\le Q(x,y),
\]
and $x=1$ is immediate. Thus at most $\lfloor t\rfloor$ orbits occur.
\end{proof}
For an odd inert prime $p$, divisibility of a component norm by $p$
allows that component to be divided by $p$. Among the retained odd
components it is nonzero. Lemma~\ref{lem:lattice} gives at most $6n/p^2$
choices, and the other component has at most $6M(n)$ choices for each
norm value. Counting either spoiled component and dividing by
$R_o(n)=12S(n)\ge18n$ gives
\begin{equation}\label{eq:tail-reps}
\frac{b_p^o(n)}{R_o(n)}\le\frac{4M(n)}{p^2}
\le\frac{15}{2}\frac{n^{1/5}}{p^2}.
\end{equation}

Let $\PP_o=\PP\setminus\{2\}$. For $P\ge5$, we need
\begin{align}
\#\{p\in\PP_o:p\le P\}&\le\frac{2P}{15}+\frac{17}{15},\label{eq:pi}\\
\sum_{\substack{p\in\PP_o\\p>P}}p^{-2}
&\le\frac{2}{15P}+\frac{8}{5P^2},\label{eq:prime-tail}\\
\sum_{p\in\PP_o}\frac2{p(p-1)}&<\frac3{20}.\label{eq:prime-main}
\end{align}
Here are elementary proofs. Apart from $5$, these primes occupy the
residues $11,17,23,29\pmod{30}$. If $A(t)$ counts positive integers in
these four residues, the discrepancy $A(t)-2t/15$ is $30$-periodic, decreases linearly
between jumps at $11,17,23,29$, and has endpoint and left-limit bounds
\[
-\frac{22}{15}\le A(t)-\frac{2t}{15}\le\frac2{15}.
\]
This proves \eqref{eq:pi}, and also
$A(t)-A(P)\le2(t-P)/15+8/5$ for $t\ge P$. Partial summation gives the all-real bound
\[
\sum_{\substack{p\in\PP_o\\p>P}}p^{-2}
\le2\int_P^\infty\frac{A(t)-A(P)}{t^3}\,dt
\le\frac2{15P}+\frac8{5P^2}.
\]
Prime $5$ contributes the extra $1$ in the counting estimate and is
absent from this tail because $P\ge5$. Finally all odd inert primes are among $6k-1$,
$k\ge1$. Bounding the tail after $k=3$ by an integral yields
\[
\sum_{p\in\PP_o}\frac2{p(p-1)}
\le\frac1{10}+\frac1{55}+\frac1{136}
+\int_3^\infty\frac{2\,dx}{(6x-2)^2}
=\frac{6569}{44880}<\frac3{20}.
\]

\subsection{Leaving a decomposition unspoiled}\label{sec:infinite}
Combine the small-prime spectral and large-prime lattice bounds,
including the condition at \(3\) in the mixed case.

Assume \eqref{eq:reduced}, put $X=n^{1/4}$ and $P=2X$, and suppose
$X\ge100$. For the odd inert primes up to $P$, equations
\eqref{eq:odd-local}, \eqref{eq:pi} and \eqref{eq:prime-main} give
\[
\sum_{\substack{p\in\PP_o\\p\le P}}\frac{b_p^o(n)}{R_o(n)}
<\frac3{20}+\frac94 X^{-6/5}
\left(\frac{4X}{15}+\frac{17}{15}\right).
\]
For the larger primes, equations \eqref{eq:tail-reps} and
\eqref{eq:prime-tail} give
\[
\sum_{\substack{p\in\PP_o\\p>P}}\frac{b_p^o(n)}{R_o(n)}
\le\frac{15}{2}X^{4/5}
\left(\frac1{15X}+\frac2{5X^2}\right).
\]
The mixed case also excludes the ramified obstruction
\eqref{eq:ramified-odd-bound}. Its total spoiled fraction is therefore
less than
\begin{equation}\label{eq:final}
\frac{29}{60}+\frac{11}{10}X^{-1/5}
+\frac{111}{20}X^{-6/5}+\frac{2}{3X^2}.
\end{equation}
Since $(5/2)^5<100$, one has $X^{-1/5}<2/5$ and
$X^{-6/5}<1/250$, while $X^{-2}\le1/10000$. Thus \eqref{eq:final} is
strictly smaller than
\[
\frac{29}{60}+\frac{11}{10}\frac25+
\frac{111}{20}\frac1{250}+\frac2{30000}
=\frac{591}{625}<1.
\]
At least one odd-component representation survives.

If $n\equiv4\pmod6$, exactly one component norm is $0$ modulo $3$,
since an Eisenstein norm is $0$ or $1$ modulo $3$. Neither norm contains
an inert prime, and neither is divisible by $9$. The component divisible
by $3$ is therefore $3b$ with $b\in\AA$, and the other is in $\AA$.
This proves the mixed statement for reduced $n\ge10^8$.

If $n\equiv2\pmod6$, both component norms are $1$ modulo $3$.
The ramified obstruction is absent, so the same strict bound applies
after omitting its contribution. A surviving representation gives two
members of $\AA$. This proves the other binary statement in the same
infinite range. Both values admit primitive coordinate representations
by Proposition~\ref{prop:primitive-classification}; the surviving
quaternion coordinates themselves need not be primitive.

\subsection{Finishing the finite ranges}\label{sec:finite}
The infinite estimates start at \(10^8\); below it we use the exact
membership sieve and complete target scans.

For $c\in\{2,4\}$ put
\[
H_c=\left\lfloor\frac{10^8-c-1}{6}\right\rfloor.
\]
Index the possible summands by $6j+1$, $0\le j\le H_c$, and set
$\varepsilon_j=1$ unless a prime $p\equiv5\pmod6$, $p\le9999$, divides
$6j+1$. For such a divisor set $\varepsilon_j=0$; negative indices also
have value zero.

This is an exact membership test for $\AA$. Each indexed integer is odd
and prime to $3$. If it contains an inert prime factor, the total number
of inert factors counted with multiplicity is even, since the integer is
$1$ modulo $3$. At least one of these factors is at most the square root,
which is less than $10000$. For a prime $p\equiv5\pmod6$, precisely the
indices $(5p-1)/6+rp$, $r\ge0$, are removed.

\begin{proposition}\label{prop:finite-certificates}
For every target $n=6k+2<10^8$, there is an $i\le35$ with
$2i\le k$ and $\varepsilon_i\varepsilon_{k-i}=1$. For every target
$n=6k+4<10^8$, there is a $j\le33$ with $3j\le k$ and
$\varepsilon_j\varepsilon_{k-3j}=1$.
\end{proposition}
\begin{proof}[Computer-assisted proof]
The standard-library program described in Appendix~\ref{app:verifier}
constructs the exact membership sieve, checks the small candidates by
direct divisor tests, and requires a witness at every target index.
Its two complete scans give the following results:
\begin{center}
\begin{tabular}{lrrr}
\toprule
family & targets & largest target & small summand bound\\\midrule
$\AA+\AA$ & $16{,}666{,}667$ & $99{,}999{,}998$ & $6i+1\le211$\\
$\AA+3\!\cdot\!\AA$ & $16{,}666{,}666$ & $99{,}999{,}994$ & $6j+1\le199$\\
\bottomrule
\end{tabular}
\end{center}
Neither scan has an uncovered target. The witnesses give, respectively,
\[
6k+2=(6i+1)+(6(k-i)+1),\qquad
6k+4=(6(k-3j)+1)+3(6j+1).
\]
All terms are positive members of the required sets. Separate NumPy
implementations reproduce every membership flag and witness; their
normalized digests agree with the standalone verifier. The integer
arithmetic and receipt conventions are specified in
Appendix~\ref{app:verifier} and the supplement.
\end{proof}
Proposition~\ref{prop:finite-certificates}, the infinite-range argument in
Section~\ref{sec:infinite}, and the initial multiplicative reduction prove
Theorem~\ref{thm:main}.

The finite witness menu cannot work for every target:

\begin{proposition}\label{prop:no-finite-menu}
For either $c=1$ or $c=3$, and every finite $F\subset\AA$, there are
infinitely many positive $n\equiv c+1\pmod6$ with
$n\notin\AA+(c\!\cdot\! F)$.
\end{proposition}
\begin{proof}
The case $F=\varnothing$ is immediate. Otherwise choose distinct odd
inert primes $q_f$, one for each $f\in F$. There are arbitrarily many
such primes: for any finite collection including $2$, the integer three
times their product minus one has an inert prime factor outside the
collection. The Chinese remainder theorem gives an arithmetic progression
of solutions to
\[
n\equiv c+1\pmod6,\qquad n\equiv cf\pmod{q_f}\quad(f\in F).
\]
Choose its positive terms larger than $c\max F$. Then $n-cf>0$ is
divisible by the forbidden prime $q_f$, so it is not in $\AA$, for every
$f\in F$.
\end{proof}
Thus the finite witness bounds $211$ and $199$ cannot be replaced by
fixed global bounds of the same kind.

\subsection{Primitive and higher sumsets}\label{sec:primitive-sumsets}
With both binary identities proved, Proposition~\ref{prop:primitive-classification}
identifies their union with the primitive norm values
$\NN=P_{-3}=\AA\sqcup(3\!\cdot\!\AA)$.
For a set $S\subset\Z_{>0}$, let $kS$ denote the sum of exactly $k$
members of $S$, with repetitions allowed. We distinguish this from a
dilation, writing $3\!\cdot\!S=\{3s:s\in S\}$.

We can now use the two binary answers in their simplest form:
\begin{equation}\label{eq:binary-input-sumsets}
\AA+\AA=\{n>0:n\equiv2\pmod6\},\qquad
\AA+(3\!\cdot\!\AA)=\{n>0:n\equiv4\pmod6\}.
\end{equation}
The mixed identity fills the second family of residue classes. Together
with the first identity, it gives the complete two-summand answer below.

\begin{proposition}\label{prop:primitive-binary}
One has
\[
\NN+\NN
=\{n\in\Z_{>0}:n\text{ is even},\ n\not\equiv0,12\pmod{18}\}.
\]
\end{proposition}
\begin{proof}
Expand the sum using Proposition~\ref{prop:primitive-classification}.
The three possibilities and their exact positive residue classes are
\[
\begin{array}{c|c}
\text{summands}&\text{residue classes modulo }18\\ \hline
 a+b\quad(a,b\in\AA)&2,8,14\\
 a+3b\quad(a,b\in\AA)&4,10,16\\
 3a+3b\quad(a,b\in\AA)&6.
\end{array}
\]
The first two rows follow from \eqref{eq:binary-input-sumsets}; the last
is three times its first identity. Their union is the stated set.
\end{proof}
The missing classes also have a direct local explanation. Every primitive
norm is odd. If their sum is divisible by $3$, both summands belong to
$3\!\cdot\!\AA$; each is $3$ modulo $18$, so their sum is $6$ modulo
$18$. This excludes $0$ and $12$ modulo $18$.

Two summands are the hard part. For more summands, the presence of $1$
does most of the work: subtract some ones, use a binary decomposition,
and put the ones back.

\begin{proposition}\label{prop:higher-sumsets}
For every $k\ge2$, one has
\[
k\AA=\{n\in\Z:n\ge k,\ n\equiv k\pmod6\}.
\]
Consequently every positive integer is a sum of at most seven elements
of $\AA$, and seven is necessary. For every $k\ge3$, one has
\[
k\NN=\{n\in\Z:n\ge k,\ n\equiv k\pmod2\}.
\]
Every positive integer is then a sum of at most four primitive norms,
and four is necessary.
\end{proposition}
\begin{proof}
For $k\AA$, positivity and congruence are necessary. Conversely, subtract
$k-2$ copies of $1$ from an integer on the right. The remainder is at
least $2$ and congruent to $2$ modulo $6$, so it is a sum of two members
of $\AA$. For $n\ge7$, choose the unique $k\in\{2,3,4,5,6,7\}$ congruent
to $n$ modulo $6$; the formula applies. For $n<7$, use ones.
A sum of $r$ elements of $\AA$ equal to $25$ has $r\equiv1\pmod6$.
Since $25=5^2\notin\AA$, it cannot have fewer than seven terms, and
\[
25=13+7+1+1+1+1+1.
\]

Every primitive norm is odd. To prove the converse for three summands,
let $n\ge3$ be odd. If $n\equiv3\pmod6$, use the formula for $3\AA$.
If $n\equiv5\pmod6$, write $n=3+(a+b)$ using the first binary identity.
If $n\equiv1\pmod6$, then $n\ge7$ and the mixed identity writes
$n=3+(a+3b)$. All three summands in each case are primitive norms.
For $k>3$, subtract $k-3$ ones and apply the three-summand result.
Thus odd integers at least $3$ use three terms and even integers at least
$4$ use four; $1$ and $2$ use one and two ones. The integer $12$ is not
a sum of two primitive norms by Proposition~\ref{prop:primitive-binary},
and parity excludes one or three terms. Since $12=3+3+3+3$, four is sharp.
\end{proof}

The two sharp examples mark the end of this chain: the binary identities
give all the higher sumsets, and $12$ and $25$ show exactly where the
universal bounds stop.

\section{Discriminant \texorpdfstring{\(-7\)}{-7}}\label{sec:minus7}

Put
\[
 Q_7(x,y)=x^2+xy+2y^2,\qquad
 P_7=\{Q_7(x,y)>0:\gcd(x,y)=1\},
\]
and let \(C_7\) contain \(1\) and the positive integers supported on
primes congruent to \(1,2,4\pmod7\). In particular, \(2\) is allowed.

\begin{theorem}\label{thm:minus7-exact}
The exact sumsets are
\[
 C_7+C_7=\{n\ge2:7\nmid n\}\setminus\{11,29\},
 \qquad
 P_7+P_7=\{N\ge2:49\nmid N\}\setminus\{7,77,203\}.
\]
For every \(N\ge2^{69}\) with \(49\nmid N\),
\[
       \#\{(a,b)\in P_7^2:a+b=N\}\ge N^{2/3}/20000.
\]
Pairs are ordered and summands are numerical values.
\end{theorem}

We write \(Q,P,C\) for these objects within this section.
The proof first produces a uniform sieve inequality on a quaternion
norm shell. Exact interval certificates connect its infinite range
to a complete finite sumset computation. A final descent removes
split prime factors, including the exceptional quotients \(11,29\).

\subsection{The value criterion and the ramified prime}

Let \(R=\Z[\omega]\), where \(\omega=(1+\sqrt{-7})/2\).
The Minkowski ideal-class bound is
\((2/\pi)\sqrt7<2\), so every ideal class has a representative of
norm one. Thus \(R\) has class number one. At an inert prime,
divisibility of a norm forces divisibility of both coordinates.
At a split prime, a primitive element can use only one of the two
conjugate prime ideals. At the ramified prime, its exponent as an
ideal divisor is at most one: the square of that prime ideal is
\((7)\). Conversely, assigning each entire split prime power to
one of its principal prime ideals, and choosing a ramified exponent
zero or one, gives a primitive generator. Therefore
\begin{equation}
                         P=C\mathbin{\dot\cup}7C.               \label{eq:m7-value}
\end{equation}
This is a statement about values; individual coordinate witnesses
used for the shell sieve need not be primitive at split primes.

Multiplication by \(\pi=\sqrt{-7}\) has matrix
\[
 M=\begin{pmatrix}-1&-4\\2&1\end{pmatrix},\qquad
 M^2=-7I,\quad \det M=7,\quad Q(Mv)=7Q(v).
\]
For a primitive vector of norm coprime to \(7\), the image is still
primitive. Indeed the determinant treats all other primes, while
both output coordinates vanish modulo \(7\) precisely when
\(2x+y\equiv0\pmod7\), which would imply \(7\mid Q(x,y)\).

Modulo \(7\), \(Q(x,y)=(x+4y)^2\). Since \(-1\) is not a square,
two nonzero squares cannot sum to zero. Every element of \(C\) is
a nonzero square modulo \(7\), and \eqref{eq:m7-value} gives
\begin{equation}
      7m\in P+P\quad\Longleftrightarrow\quad m\in C+C.           \label{eq:m7-scale}
\end{equation}
In particular \(49\mid N\) is impossible for \(N\in P+P\).
Every split prime preserves \(C\) under multiplication.

\subsection{The shell and its finite quotients}

Consider
\[
 B=(-7,-1)_{\Q},\qquad
 O=R\oplus Rj,\qquad j^2=-1,\quad ja=\bar a j .
\]
Its reduced norm is \(Q\oplus Q\).
The algebra has discriminant \(7\), and this order is maximal
\cite[Theorem 15.5.5 and Example 15.5.7]{Voight}.
Its units are \(\{\pm1,\pm j\}\): the two nonnegative component
norms sum to one, and the units of \(R\) are \(\pm1\).
The projective unit group \(\Gamma\) consequently has order two.
The projective mass formula gives total ideal-class mass
\((7-1)/12=1/2\) \cite[Theorem 25.1.1]{Voight}.
The principal class already contributes \(1/|\Gamma|=1/2\).
There is therefore one right-ideal class.

For \(7\nmid n\), every integral right ideal of norm \(n\) is
principal and has four generators. The all-ideal degree formula
\cite[Propositions 41.3.1 and 41.3.6]{Voight} gives
\begin{equation}
 r_O(n):=\#\{\alpha\in O:\operatorname{nrd}(\alpha)=n\}
                              =4\sigma(n).                    \label{eq:m7-shell}
\end{equation}
Likewise ideal factorization in \(R\) gives
\begin{equation}
 r_Q(t)=2\sum_{d\mid t}\chi_{-7}(d)
       \le2M(X)\quad(1\le t\le X),\qquad
 M(X)=\max_{1\le t\le X}
       \prod_{\substack{\ell\mid t\\\chi_{-7}(\ell)=1}}
                       (v_\ell(t)+1).                         \label{eq:m7-divisor}
\end{equation}

For an odd inert prime \(q\), reduction gives
\(G_q=\mathrm{PGL}_2(\mathbb F_q)\).
At \(7\), reduction modulo the radical gives
\[
                 G_7=\mathbb F_{49}^{\,*}/\mathbb F_7^{\,*},
\]
a cyclic group of order eight. Use the quotient
\(\Gamma\backslash\prod G_\ell\), for auxiliary levels \(7\),
\(q\), or \(q,7\), with uniform probability measure.
The image of \(\Gamma\) injects at every such level.
At odd \(q\), \(j\) cannot be scalar: its trace is zero and its
norm is one. At \(7\), \(j\notin\mathbb F_7\).
This argument includes \(q=3\).

For index \(n\) coprime to \(7\) and the added levels, the
all-ideal Hecke operator has degree \(\sigma(n)\) and satisfies
\begin{equation}
 (T_nh)(x_0)=\frac14
          \sum_{\operatorname{nrd}\alpha=n}h(\rho(\alpha)).
                                                                    \label{eq:m7-Hecke}
\end{equation}
Principalization initially gives inverse generators. Projectively
\(\alpha^{-1}=\bar\alpha\), and conjugation permutes the shell,
which proves the displayed orientation and normalization.
The operator is self-adjoint and commutes with the right finite
group action.

The global norm characters at level \(7\) are \(1,\chi_7\), where
\(\chi_7\) is the quadratic residue-field norm character.
At joint level \(q,7\) they are precisely
\begin{equation}
                        1,\ \chi_7,\ \chi_q,\ \chi_7\chi_q,     \label{eq:m7-chars}
\end{equation}
with \(\chi_q\) the determinant square character.
To check completeness, the maximal local unit norm maps are onto
away from the auxiliary levels. Reduction kernels and projective
central scalars leave only the two square classes at each auxiliary
prime. Globally, reduced norms are all positive rationals by
the Hasse--Schilling norm theorem
\cite[Main Theorem 14.7.4]{Voight}; rational square classes give
exactly \eqref{eq:m7-chars}. The strong-approximation step in
Lemma~\ref{lem:hecke-transfer} excludes other constituents having
a finite-dimensional full smooth local factor at a split place.
It is the full local factor, rather than a space of level-fixed
vectors, to which that argument applies.

Consequently Lemma~\ref{lem:hecke-transfer} gives, on the
orthogonal complement of the characters \eqref{eq:m7-chars},
\begin{equation}
                         \|T_n\|\le\tau(n)\sqrt n.             \label{eq:m7-Ramanujan}
\end{equation}
At every prime dividing \(n\), including \(2\), the quaternion
algebra is split and the local order is maximal. The all-ideal
prime-power eigenvalue is a sum of \(a+1\) monomials in two
roots of absolute value \(\sqrt\ell\), so the constant in
\eqref{eq:m7-Ramanujan} is one.

One must not remove every character of a finite right action.
For example \(\Gamma\backslash G_7\simeq C_4\) has two quartic
characters. The norm-two shell has eight pure-component points
reducing to \(\Gamma\) and four mixed points \(\pm1\pm j\)
reducing to \(h=[1+j]\). Here \(h\ne1\) and \(h^2=1\), because
\((1+j)^2=2j\). Thus
\(T_2=2I+R_h\), with spectrum \(3,3,1,1\).
The global norm characters have eigenvalue \(3\), whereas the
quartic characters have eigenvalue \(1\) and remain in the
complement in \eqref{eq:m7-Ramanujan}.

\subsection{A simultaneous ramified and inert filter}

For \(7\nmid n\), put
\[
 E(n)=\frac{\tau(n)\sqrt n}{\sigma(n)},\qquad
                     \gamma(n)=\frac{3-\chi_{-7}(n)}4 .
\]
Let \(G(n)\) count shell points for which both field norms are
\(7\)-units. These norms are necessarily positive. The two
component axes reduce to the single base point of
\(\Gamma\backslash G_7\). Its indicator \(\delta\) has mean
\(1/4\), coefficient \(1/4\) on \(\chi_7\), and complementary
squared norm \(1/8\). Apply \eqref{eq:m7-Hecke} to the correlation
of \(\delta\) with itself, and use \eqref{eq:m7-Ramanujan}.
The resulting lower bound is
\begin{equation}
                 \frac{G(n)}{4\sigma(n)}
                       \ge\gamma(n)-\tfrac12 E(n).             \label{eq:m7-good7}
\end{equation}
If \(\chi_{-7}(n)=-1\), an axis is impossible already modulo \(7\);
then \(G(n)=4\sigma(n)\) exactly.

For inert \(q\nmid n\), the invertible residues with one field
component zero form the normalizer \(H_q\) of a nonsplit torus.
It contains the unit image and has order \(2(q+1)\), hence fraction
\[
                            \mu_q=\frac{2}{q(q-1)}
\]
in \(G_q\). The determinant character has mean zero on \(H_q\),
because the torus norm is onto \(\mathbb F_q^*\).

Retain the ramified filter on the joint quotient. Let \(u\) require
the \(q\)-coordinate in \(H_q\) and the \(7\)-coordinate in
\(\Gamma_7=\{1,j\}\). Let \(v\) require the same \(q\)-condition and
the complementary \(7\)-condition. Both are right-invariant under
\(H_q\times\Gamma_7\), and the base orbit is the support of \(u\).
Consequently
\[
                     (T_nv)(x_0)
                       =\frac{\langle u,T_nv\rangle}{\mathbb E u}.
\]
This identity does not require \(v(x_0)=1\).
Writing \(a=\mu_q/4\), the coefficients on the four characters
in \eqref{eq:m7-chars} are respectively
\[
             (a,a,0,0)\quad\hbox{and}\quad(3a,-a,0,0).
\]
The complementary squared norms are \(a-2a^2\) and \(3a-10a^2\).
If \(b_q(n)\) counts points bad at \(q\) inside the \(7\)-unit shell,
Cauchy's inequality and \eqref{eq:m7-Ramanujan} therefore give
\begin{equation}
\begin{aligned}
 \frac{b_q(n)}{4\sigma(n)}
 &\le \gamma(n)\mu_q+
          \sqrt{(1-\mu_q/2)(3-5\mu_q/2)}\,E(n)\\
 &\le \gamma(n)\mu_q+\tfrac74 E(n).                            \end{aligned}\label{eq:m7-smallq}
\end{equation}
For \(\chi_{-7}(n)=-1\), omit level \(7\). The ordinary \(H_q\)
indicator has complementary squared norm \(\mu_q(1-\mu_q)\);
the error in \eqref{eq:m7-smallq} improves to \(E(n)\).

If \(q\mid n\), anisotropy forces both coordinate blocks to be
divisible by \(q\) as soon as either is. The spoiled count is zero
when \(v_q(n)=1\), and otherwise is exactly \(G(n/q^2)\).
Thus
\begin{equation}
 \frac{b_q(n)}{4\sigma(n)}
       \le\frac{\sigma(n/q^2)}{\sigma(n)}
           <q^{-2}\le\gamma(n)\mu_q.                           \label{eq:m7-targetprime}
\end{equation}
No level-\(q\) operator is applied to an index divisible by \(q\).

For large primes use geometry instead. Row integration gives
\[
 S_Q(X):=\#\{(x,y):0<Q(x,y)\le X\}
 \le \frac{2\pi}{\sqrt7}X+(2+4/\sqrt7)\sqrt X\le3X .
\]
For integers \(X\ge36\), the last inequality follows from
\(\pi<22/7\), \(\sqrt7>66/25\), and
\(50/21+58/99<3\). The finite certificate checks \(1\le X\le35\);
flooring extends the result to real \(X\).
A nonzero \(q\)-divisible block is \(q\) times a nonzero vector.
Choose its orientation, count it by \(3n/q^2\), and use
\eqref{eq:m7-divisor} for the other block. Hence
\begin{equation}
                         b_q(n)\le12M(n)n/q^2.                \label{eq:m7-largeq}
\end{equation}
Only \(q\le\sqrt n\) can occur.

Let \(\mathcal I\) be the inert primes and put
\[
 B=\sum_{q\in\mathcal I}\mu_q,\quad
 \Pi(z)=\#\{q\in\mathcal I:q\le z\},\quad
 T(z)=\sum_{\substack{q\in\mathcal I\\q>z}}q^{-2}.
\]
A union bound using \eqref{eq:m7-good7}--\eqref{eq:m7-largeq}
leaves a shell proportion at least
\begin{equation}
 \gamma(n)(1-B)
       -E(n)\{\tfrac12+\tfrac74\Pi(z)\}-3M(n)T(z).              \label{eq:m7-sieve}
\end{equation}
In the negative-character case the sharper sufficient inequality is
\begin{equation}
                  E(n)\Pi(z)+3M(n)T(z)<1-B.                  \label{eq:m7-negative}
\end{equation}
A surviving pair has positive norms in \(C\), so proves \(n\in C+C\).

\subsection{Complete arithmetic envelopes}

The inert primes belong to \(3,5,13\pmod {14}\). Counting those
progressions, then bounding each decreasing tail by its first term
and integral, gives
\begin{equation}
 \Pi(z)\le3z/14+13/14,\qquad T(z)\le3/(14z)+3/z^2.              \label{eq:m7-progression}
\end{equation}
For the count, \(13/14\) is the largest discrepancy within one
period; this is checked over the fourteen residue positions.

Here and below, numerical certificate statements use exact integers
or rational numbers. Set \(R_0=2^{19}\), \(D_0=2^{64}\).
Let \(a_r\) be the least integer greater than \(R_0\) in residue
\(r\pmod {14}\), for \(r=3,5,13\), and put
\[
 \overline B=
 \frac1{D_0}\sum_{\substack{q\in\mathcal I\\q\le R_0}}
            \left\lceil\frac{2D_0}{q(q-1)}\right\rceil
 +\frac{2(R_0+1)}{R_0}
       \sum_{r=3,5,13}\left(\frac1{a_r^2}+\frac1{14a_r}\right).
\]
Since \(\mu_q\le2(R_0+1)/(R_0q^2)\) above \(R_0\), this is an
upper bound for \(B\). Exact evaluation gives
\begin{equation}
                         B\le\overline B<47/100.               \label{eq:m7-B}
\end{equation}

The finite Euler calculations also give
\begin{equation}
 M(X)\le8X^{1/6},\qquad
 E(n)<\frac{91}{20}n^{-1/3}\quad(n\hbox{ inert-supported}),\qquad
 E(n)\le15n^{-1/3}\quad(7\nmid n).                              \label{eq:m7-Euler}
\end{equation}
We give the completeness bounds for these computations.
For \(M(X)^6/X\), each split prime contributes
\((a+1)^6/\ell^a\). For \(\ell\ge64\) it is at most one,
using \(a+1\le2^a\). Below \(64\), exponents through \(8\) suffice:
the subsequent ratios are at most \((10/9)^6/2<1\).
The exact product of the finite maxima is below \(8^6\).

For \(E(n)^6n^2\), the prime-power factor is
\begin{equation}
                  W_\ell(a)=
               \frac{(a+1)^6\ell^{5a}}{\sigma(\ell^a)^6}.       \label{eq:m7-W}
\end{equation}
Its next/current ratio is strictly less than
\(((a+2)/(a+1))^6/\ell\).
At inert primes below \(64\), caps \(4\) at \(3\), \(3\) at \(5\),
and \(1\) at \(13,17,19,31,41,47,59,61\) therefore suffice.
All larger primes have factor at most one. Their exact product
is less than \((91/20)^6\).
For all primes other than \(7\), use caps \(8,4,3,2\) at
\(2,3,5,11\), and \(1\) at the other primes below \(64\).
Their product is less than \(15^6\). This proves every bound
in \eqref{eq:m7-Euler} without an upper bound on \(n\).

For smaller ranges we use exact envelopes. A maximizer defining
\(M(U)\) uses nonincreasing exponents on an initial segment of the
smallest split primes: interchanging out-of-order exponents lowers
the integer cost and preserves the divisor product.
A recursion through \(U=2^{54}\), recording every initial prefix
and nonincreasing exponent profile of cost at most \(U\), has
\(2556\) states. Its completeness follows because the next
prime-prefix product exceeds \(U\), and no exponent exceeds
\(\lfloor\log_2U\rfloor\).

For \(E\), enumerate the \(5120\) tuples within the inert caps
above, retaining integer cost and the product of
\eqref{eq:m7-W}. Partition them by
\[
                 (v_3(n),v_5(n))\in\{0,1,\ge2\}^2.
\]
Deleting primes at least \(64\) and capping the other exponents
increases the normalized factor and reduces the cost, preserving
this category. Thus the cost-restricted maxima dominate all
inert-supported \(n\le U\). Take their upward sixth roots with
denominator \(10^6\), verified by sixth powers, and call the result
\(c_{a,b}(U)\). On \(L\le n\le U\) in category \((a,b)\),
\begin{equation}
                      E(n)\le
                  \frac{c_{a,b}(U)}{\lfloor L^{1/3}\rfloor}.    \label{eq:m7-localE}
\end{equation}
The global frontier is defined in the same way without categories.

\subsection{The finite interval certificate}

A sharper large-prime count is used when \(\chi_{-7}(n)=1\).
The ordered nonzero square residues summing to \(n\pmod7\)
are uniquely \(n/2,n/2\). Define
\[
 S_r(X)=\#\{(x,y):0<Q(x,y)\le X,\ Q(x,y)\equiv r\pmod7\},
 \quad F(X)=\max_{r=1,2,4}S_r(X).
\]
If one block is \(q\alpha\), then
\(Q(\alpha)\equiv n/(2q^2)\pmod7\).
The complete ordinary point table is computed through \(X_0=2^{18}\).
For \(0\le y\le\lfloor\sqrt{4X_0/7}\rfloor\), set
\(h=\lfloor\sqrt{4X_0-7y^2}\rfloor\) and enumerate
\[
          -\lfloor(h+y)/2\rfloor\le x\le\lfloor(h-y)/2\rfloor.
\]
Weight a row by two when \(y>0\) and by one at \(y=0\);
simultaneous sign reversal supplies the omitted rows.
This lists every signed vector. The individual coefficients are
also checked against \(2\sum_{d\mid t}\chi_{-7}(d)\).
The first seven positive \(F\)-values are \(2,4,4,6,6,6,6\).

Fix an interval \([L,U]\) and include the first \(j\) inert primes
as small primes, always including \(3,5\).
Every omitted \(q\le\sqrt U\) is required to satisfy
\(\lfloor U/q^2\rfloor\le X_0\).
For category \((a,b)\in\{0,1,2\}^2\), where \(2\) denotes
valuation at least two, put
\[
 D_{a,b}=\frac{3^a}{\sigma(3^a)}\frac{5^b}{\sigma(5^b)},\qquad
 d=\#\{p\in\{3,5\}:p\mid n\}.
\]
Since \(p^a/\sigma(p^a)\) decreases with \(a\),
\(n/\sigma(n)\le D_{a,b}\).
For \(\chi_{-7}(n)=1\), the large-prime error is at most
\begin{equation}
 \frac{M(U)D_{a,b}}L
       \sum_{\substack{q\in\mathcal I\ {\rm omitted}\\q\le\sqrt U}}
                              F(\lfloor U/q^2\rfloor).         \label{eq:m7-Ftail}
\end{equation}
The factor is \(M\), because the two orientations and the bound
\(2M(U)\) for the other block are divided by \(4\sigma(n)\).

A known divisor \(p=3\) or \(5\) needs no spectral error.
In \eqref{eq:m7-targetprime} its cost is
\(\delta_p=0\) at valuation one and \(p^{-2}\) above it.
Its baseline refund is \(\gamma\mu_p-\delta_p\).
For \(e\) given by \eqref{eq:m7-localE}, a sufficient
positive-character test is consequently
\begin{equation}
 e\{\tfrac12+\tfrac74(j-d)\}
       +\hbox{the term in \eqref{eq:m7-Ftail}}
 <
 \tfrac12(1-\overline B)+
           \sum_{\substack{p=3,5\\p\mid n}}(\mu_p/2-\delta_p).
                                                                    \label{eq:m7-finetest}
\end{equation}
For the negative character use small error \(e(j-d)\),
large error
\(3M(U)D_{a,b}\sum_{q\ {\rm omitted},q\le\sqrt U}q^{-2}\),
and baseline \(1-\overline B+\sum(\mu_p-\delta_p)\).
Reciprocal squares are rounded upward with denominator \(D_0\).

\begin{lemma}[Exact interval certificate]\label{lem:m7-intervals}
Every inert-supported \(n\ge2^{24}\), and every split prime
\(n\ge2^{24}\), belongs to \(C+C\).
\end{lemma}

\begin{proof}
Here is the complete finite part of the certificate.
Partition \([2^{24},2^{37})\) at all points
\(2^k+j2^{k-4}\), \(24\le k\le36\), \(0\le j\le16\),
and at every jump in the \(M\)- or category \(E\)-frontiers.
The resulting \(257\) adjacent integer intervals are checked to
have no gap. On each interval test both character signs and
all nine valuation categories by \eqref{eq:m7-finetest} and its
negative-character version. Also test the positive-character
boundary \(\tau(n)\le4\), with \(e=4/\lfloor\sqrt L\rfloor\)
and no category discounts. There are \(257\cdot19=4883\) cases.
For each case choose the allowed prime cut minimizing its rational
error. This can be found by comparing the cost of one more
spectral term with the decrease of the large-prime tail; those
decreases are nonincreasing. Direct enumeration of every allowable
cut gives the same finite test.

Every case has margin greater than \(1/64\), with all point-table
queries at most \(X_0\) and required primes below \(R_0\).
The exact worst-case parameters and error are recorded under
\texttt{fine\_interval\_certificates.worst\_case} in the supplement's
\(-7\) receipt.

For \(37\le k\le53\), put \(L=2^k\), \(U=2^{k+1}-1\),
\(d_k=M(U)\), and let \(e_k\) come from the global \(E\)-frontier.
The seventeen exact tests are
\begin{equation}
 e_k\{\tfrac12+\tfrac74\Pi(z_k)\}+3d_kT(z_k)
                      <(1-\overline B)/2-1/64.                \label{eq:m7-highbins}
\end{equation}
The prime sum through \(R_0\) and the three progression integrals
define the rational tail. The cut again minimizes the displayed
error. All seventeen cases pass. The certificate additionally
checks \(4\lfloor L^{1/3}\rfloor\le\lfloor\sqrt L\rfloor\).
Since its global normalized \(E\)-constant is at least one,
\(4/\sqrt n\le e_k\); these tests cover split primes as well.

For the infinite tail \(n\ge2^{54}\), take
\(z=(7/4)n^{1/4}\) in \eqref{eq:m7-sieve}.
For inert-supported \(n\), \eqref{eq:m7-Euler} bounds the error by
\[
 \frac{185799}{31360}n^{-1/12}
      +\left(\frac{17}{8}\frac{91}{20}+\frac{1152}{49}\right)n^{-1/3}.
\]
Using \((45/2)^{12}<2^{54}\), \(n^{1/3}\ge2^{18}\), this is
less than \(53/200\), with margin
\(9574319/6165626880>1/1024\).
The baseline is greater than \(53/200\) by \eqref{eq:m7-B}.
For \(\tau(n)\le4\), \(E(n)\le4n^{-1/2}\le(91/20)n^{-1/3}\),
so the same infinite tail applies. The three consecutive ranges
cover the asserted families. All finite tables and integer
roundings are reproduced by the submitted certificate program.
\end{proof}

\subsection{Finite coverage and exceptional descent}

For \(B_0=2^{24}\), the submitted computation constructs every
\(P\)-membership flag in two ways: complete primitive coordinate
enumeration and the factorization criterion \eqref{eq:m7-value}.
The full bytearrays agree. Deleting multiples of \(7\) gives the
complete \(C\)-flags. There are respectively \(2490663\) and
\(2161776\) flagged values.

For completeness, the coordinate enumeration may restrict to
\(y\ge0\) and \(x\ge-y/2\), since simultaneous negation and
conjugation preserve norm and gcd. The inequality
\((2x+y)^2+7y^2\le4B_0\) then gives finite exact bounds.
For each value flag array \(A\), form its binary integer
\(B_A=\sum_{j\le B_0}A(j)2^j\) and the truncated union
\[
       U_A=\bigvee_{\substack{1\le a\le5000\\A(a)=1}}(B_A\ll a).
\]
Here \(\vee\) is bitwise union and \(\ll\) is an exact integer
shift. Every set bit has actual positive summands.
The \(1050\) primitive anchors and \(903\) core anchors cover every
locally eligible target through \(B_0\), except respectively
\(\{7,77,203\}\) and \(\{11,29\}\).
Every omitted bit is tested by a complete positive-pair search
through half the target; none has a representation. The union
also has no locally forbidden bit. No summand above \(B_0\)
can contribute to a target in this range.
Membership arrays are compared before hashing; the stored hashes
are identifiers of these exact finite objects, not substitutes
for reconstructing and comparing them.

Suppose there were a least exception \(n\) to the asserted
\(C+C\) identity outside \(11,29\). Finite coverage makes
\(n>B_0\). If a split prime \(q\mid n\), multiplicative closure
and leastness imply \(n/q\in\{1,11,29\}\).
The first case makes \(n\) a split prime and is covered by
Lemma~\ref{lem:m7-intervals}. In the other cases,
\(n=11q\) or \(29q\). Division by \(11\) or \(29\), which are
themselves split primes, shows that \(q\) must be \(11\) or \(29\);
otherwise a smaller represented target lifts. The only products
left are already represented:
\[
                 121=8+113,\qquad
                 319=2+317,\qquad
                 841=32+809.
\]
All summands lie in \(C\). With no split prime factor, \(n\) is
inert-supported, again contradicting Lemma~\ref{lem:m7-intervals}.
This proves the core identity. The exclusions modulo \(7\)
were proved earlier, and
\[
                  C\cap[1,29]=
                  \{1,2,4,8,11,16,22,23,29\}
\]
checks the two exceptional nonrepresentations directly.

For \(7\nmid N\), the core identity supplies primitive values
except at \(11,29\); the patches \(11=4+7\) and \(29=1+28\)
use values in \(P\). If \(7\mid N\), \eqref{eq:m7-scale}
shows that failure occurs exactly at quotient \(1,11,29\),
hence at \(7,77,203\). Multiples of \(49\) are impossible.
This proves the two exact identities in Theorem~\ref{thm:minus7-exact}.

\subsection{The explicit lower bound}

For arbitrary \(7\nmid n\), use the last bound in
\eqref{eq:m7-Euler}, put \(z=n^{1/4}\), and use the weaker
\(\Pi(z)\le3z/14+3/2\). The error in \eqref{eq:m7-sieve} is at most
\[
                         \frac{603}{56}n^{-1/12}
                                  +\frac{951}{8}n^{-1/3}.
\]
For \(n\ge2^{66}\), \(n^{1/12}>45\), \(n^{1/3}\ge2^{22}\);
the error is at most \(281051653/1174405120\).
Its distance below \(53/200\) is
\(150828519/5872025600>1/40\).
Since \(4\sigma(n)\ge4n\), at least \(n/10\) coordinate points
survive. Each ordered value pair has at most
\((2M(n))^2\le256n^{1/3}\) coordinate witnesses by
\eqref{eq:m7-divisor}. Thus it yields at least
\(n^{2/3}/2560\) ordered \(C\)-pairs.

For \(N\ge2^{69}\), \(49\nmid N\), write \(N=7^en\) with
\(e=0\) or \(1\). Then \(n>2^{66}\).
Multiply both core values by \(7^e\), using \eqref{eq:m7-value}.
This injects the value pairs into \(P^2\).
As \(7^{2/3}<4\), the resulting lower bound is stronger than
\(N^{2/3}/20000\), as required.

\section{Discriminant \texorpdfstring{\(-8\)}{-8}}\label{sec:minus8}

Put
\[
 Q_8(x,y)=x^2+2y^2,\qquad
 P_8=\{Q_8(x,y)>0:\gcd(x,y)=1\},
\]
and let \(C_8\) contain \(1\) and the positive integers whose prime
factors are \(1\) or \(3\pmod8\).

\begin{theorem}\label{thm:minus8-exact}
There are no exceptional admissible targets:
\[
\begin{aligned}
 C_8+C_8&=\{N\ge2:N\ {\rm even},\ 8\nmid N\},\\
 C_8+2C_8&=\{N\ge3:N\ {\rm odd}\},\\
 P_8+P_8&=\{N\ge2:16\nmid N\}.
\end{aligned}
\]
For every \(N\ge2^{78}\) with \(16\nmid N\),
\[
              \#\{(a,b)\in P_8^2:a+b=N\}
                       \ge N^{2/3}/4800 .
\]
\end{theorem}

Write \(Q,P,C\) for these objects in this section.
The exact dyadic shell formulas will supply both a large-core
theorem and an analytic prime boundary. Sharper selected-shell
bounds then reduce the remaining work to \(107\) rational interval
tests and complete finite core coverage.

\subsection{Primitive values and dyadic reduction}

The ring \(R=\Z[\sqrt{-2}]\) is norm Euclidean:
rounding both coordinates leaves error norm at most
\(1/4+2/4=3/4<1\). Thus it is principal.
An inert prime, congruent to \(5,7\pmod8\), dividing a norm
divides both coordinates. Primitivity permits the ramified
prime ideal of norm two to exponent at most one.
For split primes, orient each full prime power to one of the two
conjugate principal prime ideals. These observations prove
\begin{equation}
                        P=C\mathbin{\dot\cup}2C.               \label{eq:m8-value}
\end{equation}
Every \(C\)-value is \(1\) or \(3\pmod8\). Consequently
\begin{equation}
                   P+P=(C+C)\cup2(C+C)\cup(C+2C).              \label{eq:m8-union}
\end{equation}
The first two terms have residues respectively \(2,4,6\pmod8\)
and \(4,8,12\pmod {16}\), whereas the last has odd targets
at least three. This proves every local exclusion in the theorem;
the two core identities imply the full identity.

Multiplication by \(\varpi=\sqrt{-2}\) acts by
\[
                   (x,y)\longmapsto(-2y,x).
\]
It bijects primitive odd-norm vectors with primitive even-norm
vectors; the latter have even first coordinate and odd second
coordinate, and the inverse is \((X,Y)\mapsto(Y,-X/2)\).
At odd primes the determinant is a unit. Thus every division or
multiplication by two below is justified on the indicated parity
class; no general closure of primitive vectors under doubling is
being assumed.

\subsection{Exact dyadic shell formulas}

Let \(r(N)\) count the full signed ordered \(Q\oplus Q\) shell,
let \(s(N)\) count \(Q\oplus4Q\), and let \(G_2(N)\) count shell
points for which neither binary coordinate pair is divisible by
two. Only dyadic primitivity is imposed in \(G_2\).
With \(\sigma(t)=0\) for nonpositive or nonintegral \(t\), define
\[
 f_{32}(\tau)=\eta(4\tau)^2\eta(8\tau)^2
     =\sum_{N\ge1}a_Nq^N
     =q\prod_{j\ge1}(1-q^{4j})^2(1-q^{8j})^2 .
\]
Then
\begin{equation}
\begin{aligned}
 r(N)&=4\sigma(N)-4\sigma(N/2)+8\sigma(N/4)-32\sigma(N/8),\\
 s(N)&=\sigma(N)-\sigma(N/2)+8\sigma(N/16)-32\sigma(N/32)+a_N,\\
 G_2(N)&=r(N)-2s(N)+r(N/4).                                  \end{aligned}\label{eq:m8-theta}
\end{equation}
We include the modular verification, so these formulas do not
depend on extrapolating a finite list of shell counts.

The even Gram matrices of \(Q\oplus Q\) and \(Q\oplus4Q\)
have levels \(8,32\) and square determinants \(64,1024\).
Their theta series therefore belong respectively to
\(M_2(\Gamma_0(8))\) and \(M_2(\Gamma_0(32))\), with trivial
character. Put
\(E_2(\tau)=1-24\sum_{n\ge1}\sigma(n)q^n\).
The proposed Eisenstein series are
\[
\begin{aligned}
 E_r&=-\tfrac1{24}
       \{4E_2(\tau)-4E_2(2\tau)+8E_2(4\tau)-32E_2(8\tau)\},\\
 E_s&=-\tfrac1{24}
       \{E_2(\tau)-E_2(2\tau)+8E_2(16\tau)-32E_2(32\tau)\}.
\end{aligned}
\]
To verify holomorphy at all cusps, write
\[
 D_d(\tau)=dE_2(d\tau)-E_2(\tau)
    =\frac1{2\pi i}\frac d{d\tau}
           \log\frac{\Delta(d\tau)}{\Delta(\tau)} .
\]
The quotient is a modular function, nonzero in the upper
half-plane and meromorphic at cusps. If at a cusp of width \(h\)
it is \(q_c^\nu U(q_c)\), \(U(0)\ne0\), its logarithmic derivative
has expansion
\[
                    \frac1h\left(\nu+
                              q_c\frac{U'(q_c)}{U(q_c)}\right).
\]
There is no cusp pole. Hence \(D_d\) is holomorphic of weight two,
and
\[
 E_r=D_2/12-D_4/12+D_8/6,\qquad
 E_s=D_2/48-D_{16}/48+D_{32}/24
\]
have the required levels. Both have constant term one.

Martin--Ono \cite[Theorem 1, level-32 row]{MartinOno} identify
\(f_{32}\) as a normalized weight-two newform.
The Sturm bounds are \(2\) at level \(8\) and \(8\) at level
\(32\) \cite[Theorem 1]{Sturm}. The necessary coefficient lists
are
\[
\begin{array}{c|rrrrrrrrr}
 N&0&1&2&3&4&5&6&7&8\\ \hline
 {}[q^N]\Theta_{Q\oplus Q}&1&4&8&&&&&&\\
 {}[q^N]E_r&1&4&8&&&&&&\\
 {}[q^N]\Theta_{Q\oplus4Q}&1&2&2&4&4&4&8&8&8\\
 {}[q^N](E_s+f_{32})&1&2&2&4&4&4&8&8&8
\end{array}
\]
They follow by direct lattice enumeration, divisor sums, and
truncated multiplication of the displayed eta product.
All coefficients are integers. Apply Sturm's congruence theorem
modulo every rational prime: each coefficient of the difference
is divisible by every prime, so is zero.
This proves the first two formulas in \eqref{eq:m8-theta};
the last is inclusion-exclusion.

The CM formula in \cite[Theorems 2 and 3]{MartinOno} gives
\(|a_p|\le2\sqrt p\) at every odd prime, with \(a_p=0\) for
\(p\equiv3\pmod4\). Its unramified Hecke roots have modulus
\(\sqrt p\); the Euler recurrence and multiplicativity imply
\(|a_N|\le\tau(N)\sqrt N\) for odd \(N\).
The eta product is supported on \(N\equiv1\pmod4\), so its
even coefficients vanish.

Write \(N=2^em\), \(m\) odd. For \(0\le e\le3\),
\[
 r(N)=4c_e\sigma(m),\qquad (c_0,c_1,c_2,c_3)=(1,2,6,6),
\]
and
\begin{equation}
 (G_2(m),G_2(2m),G_2(4m),G_2(8m))
   =(2\sigma(m)-2a_m,\ 4\sigma(m),\
                               20\sigma(m),\ 16\sigma(m)).     \label{eq:m8-dyadic}
\end{equation}
For \(e\ge4\), \(G_2(N)=0\).

\subsection{The nonmaximal dyadic order and Hecke bound}

Let \(H\) be the Hurwitz order in Hamilton's quaternion algebra,
with generators \(I,J,K\). Put \(\iota=I+J\), \(j=K\), and
\[
 O=\Z[\iota]\oplus\Z[\iota]j
   =\{a+bI+cJ+dK:a,b,c,d\in\Z,\ b\equiv c\pmod2\}.
\]
Here \(\iota^2=-2\), \(j^2=-1\), \(j\iota=-\iota j\),
and the norm is \(Q\oplus Q\).
This order has index four in \(H\); it is not maximal at two.

We verify its locally principal right-ideal class number directly.
The Hurwitz order is norm Euclidean. After rounding a real
quaternion to an integer vector, let its coordinate errors be
\(|r_i|\le1/2\), and put \(s=\sum r_i^2\).
The squared distance to an appropriate half-integer vector is
\(s-\sum|r_i|+1\). Since \(s\le\frac12\sum|r_i|\), one of the
two distances is at most \(1/2\).
Thus all Hurwitz right ideals are principal.

Away from two, \(O_\ell=H_\ell\).
Normalize the additive volume of \(H_2\) to one.
Its half-integer coset consists of odd-norm elements, as does
half its integer coset; hence
\(\operatorname{vol}(H_2^\times)=3/4\).
The additive volume of \(O_2\) is \(1/4\), and half its elements
have odd norm, so
\(\operatorname{vol}(O_2^\times)=1/8\).
The unit index is six. The \(24\) Hurwitz units have stabilizer
\[
                    O^\times=\{\pm1,\pm K\}
\]
of size four on these cosets, so act transitively.
Principalization in \(H\), followed by this unit transitivity
at two, principalizes every locally principal \(O\)-ideal.

The dyadic unit norm map is onto \(\Z_2^\times\).
Indeed \(1\), \(1+\iota\), \(1+\iota+\iota j\),
\(1+\iota+2j\) have norms \(1,3,5,7\).
Their inverses belong to \(O_2\).
Every \(2\)-adic unit is one of these four norms times a
unit square, supplied by a rational \(2\)-adic scalar.

For odd inert \(p\), reduction gives \(O/pO=M_2(\mathbb F_p)\).
The projective unit image \(\Gamma_p\) has order two, and the
fine quotient is \(Y_p=\Gamma_p\backslash\mathrm{PGL}_2(\mathbb F_p)\),
with uniform measure. Class number one identifies this quotient
with the adelic congruence quotient: its stabilizer is precisely
the projective unit image. To check this, local scalar
corrections have even norm valuations and combine into one
rational scalar, leaving an \(O\)-unit.
For \(p\nmid n\), define concretely
\begin{equation}
 (T_nh)(\Gamma_pg)
    =\frac14\sum_{\operatorname{nrd}\alpha=n}
                             h(\Gamma_p\rho_p(\alpha)g).       \label{eq:m8-Hecke}
\end{equation}
For odd \(m\), this is the all-integral-ideal operator, of degree
\(\sigma(m)\). Inverse principal generators give the displayed
orientation by quaternion conjugation. The global norm characters
on \(Y_p\) are exactly \(1\) and the determinant square character
\(\chi_p\). The norm surjectivity just proved prevents an
additional dyadic character. At \(p\), central scalars and the
reduction kernel leave only determinant square classes.
Lemma~\ref{lem:hecke-transfer}, including its strong-approximation
exclusion of finite-dimensional split-place factors, therefore yields
\begin{equation}
             \|T_m\|_{\{1,\chi_p\}^{\perp}}
                                  \le\tau(m)\sqrt m
                  \quad(m\ {\rm odd},\ p\nmid m).             \label{eq:m8-Ramanujan}
\end{equation}
All primes dividing \(m\) have maximal split local level.
No unramified theorem at two has been used.

For \(0\le e\le3\), let \(A_e=T_{2^e}\) be given by
\eqref{eq:m8-Hecke}. It is self-adjoint with nonnegative entries,
row sum \(c_e\), and norm at most \(c_e\).
It has \(\chi_p\)-eigenvalue
\((2/p)^ec_e\). Coprime local factorization gives
\begin{equation}
                       T_{2^em}=A_eT_m=T_mA_e.                \label{eq:m8-factor}
\end{equation}
For example, for \(\alpha\in O\) of norm \(2^em\), the right
superideal with localization \(O_2\) at two and
\(\alpha O_\ell\) at odd primes is integral, locally principal,
and of norm \(m\). Write it as \(\beta O\),
\(\operatorname{nrd}\beta=m\); then
\(\alpha=\beta\gamma\), \(\operatorname{nrd}\gamma=2^e\).
Exactly four choices differ by an \(O\)-unit. Reversing the
coprime local factors gives commutation. Thus the complementary
norm of \(T_N\) is at most \(c_e\tau(m)\sqrt m\).

\subsection{The uniform sieve and its infinite ranges}

Put
\[
\begin{aligned}
 \mathcal I&=\{p\ {\rm prime}:p\equiv5,7\pmod8\},\\
 E(m)&=\frac{\tau(m)\sqrt m}{\sigma(m)},\\
 M(X)&=\max_{1\le t\le X}
          \prod_{\substack{\ell\mid t\\\ell\equiv1,3(8)}}
                                      (v_\ell(t)+1).
\end{aligned}
\]
Let \(b_p(N)\) count full-shell points with at least one binary
coordinate pair divisible by \(p\).
For \(p\nmid N\), that condition is the nonsplit-torus normalizer
\(H_p\), of order \(2(p+1)\).
Its fraction in \(\mathrm{PGL}_2(\mathbb F_p)\) is
\(\mu_p=2/(p(p-1))\).
Its indicator \(u\) has mean \(\mu_p\), zero coefficient on
\(\chi_p\), and
\(\|u-\mu_p\|^2=\mu_p(1-\mu_p)\), since the torus norm is onto.
The operator commutes with the right action and is constant on
the support of \(u\). Thus
\(\langle u,T_Nu\rangle=\mu_pb_p(N)/4\).
Equations \eqref{eq:m8-Ramanujan}--\eqref{eq:m8-factor} give
\begin{equation}
                  \frac{b_p(N)}{r(N)}
                      \le\mu_p+(1-\mu_p)E(m)
                      \le\mu_p+E(m).                          \label{eq:m8-small}
\end{equation}
If \(p\mid N\), anisotropy forces both blocks divisible by \(p\).
The spoiled count is zero at valuation one; otherwise its ratio
is \(\sigma(m/p^2)/\sigma(m)<p^{-2}\le\mu_p\).
This treats every target valuation without applying a
level-\(p\) estimate to an index divisible by \(p\).

For a first bound on large primes,
\[
  \#\{(x,y):0<x^2+2y^2\le X\}
       \le\pi X/\sqrt2+(2+\sqrt2)\sqrt X\le4X .
\]
The last inequality holds for \(X\ge4\); the three smaller
integer bounds give \(2,4,8\) points. Flooring gives real \(X\).
In the \(G_2\)-shell both blocks are nonzero, and
\(r_Q(t)\le2M(N)\). Choose the divisible block, count its
quotient vector, and use this bound for the other block.
The large-\(p\) spoiled proportion is at most
\begin{equation}
                    L_eM(N)p^{-2},\qquad
               L_e=\frac{4\cdot2^e}{c_e}\le\frac{16}{3}.       \label{eq:m8-coarsetail}
\end{equation}
Also
\begin{equation}
\begin{aligned}
 B:=\sum_{p\in\mathcal I}\mu_p&<3/16,\\
 \Pi(P):=\#\{p\in\mathcal I:p\le P\}&\le P/4+1,\\
 \sum_{\substack{p\in\mathcal I\\p>P}}p^{-2}
                    &\le1/(4P)+2/P^2.                       \end{aligned}\label{eq:m8-progression}
\end{equation}
The last two statements follow from the progressions \(5,7\pmod8\).
For the first, sum inert primes below \(64\) exactly and bound
the rest by
\[
 \frac52\left(\frac1{69^2}+\frac1{8\cdot69}
                  +\frac1{71^2}+\frac1{8\cdot71}\right).
\]
The resulting bound is
\(B<3/16\); its exact rational value is in the supplement.

By \eqref{eq:m8-dyadic}, \(G_2(N)/r(N)\ge1/2-E(m)/2\).
A sufficient condition for a positive surviving shell is
\begin{equation}
 B+E(m)(P/4+3/2)
      +L_eM(N)\{1/(4P)+2/P^2\}<1/2.                          \label{eq:m8-coarse}
\end{equation}
Surviving norms are positive, have no inert factor, and satisfy
the dyadic condition in \eqref{eq:m8-value}; their values lie in \(P\).

The complete finite Euler products give
\begin{equation}
\begin{aligned}
 M(X)&\le6X^{1/6},& M(X)&\le2X^{1/4},\\
 \tau(m)&\le7m^{1/6}\quad(m\ {\rm inert\!-\!supported}),&
 \tau(m)&\le42m^{1/6}\quad(m\ {\rm odd}).                       \end{aligned}\label{eq:m8-Euler}
\end{equation}
For the sixth-power bounds, maximize
\((a+1)^6/p^a\) at each odd prime below \(64\), over \(0\le a\le6\).
The factors decrease afterwards, and factors at primes at least
\(64\) are at most one by \(a+1\le2^a\).
The split and inert products are respectively below \(6^6,7^6\);
their product gives \(42^6\).
For the fourth-power split bound only primes \(3,11\) contribute,
and their product is \(4096/297<2^4\).
These calculations establish \eqref{eq:m8-Euler} for all \(X,m\).

Since \(N\le8m\), \(M(N)\le9m^{1/6}\).
For arbitrary odd \(m\), use \(P=m^{1/4}\) in
\eqref{eq:m8-coarse}. The terms after \(B\) are at most
\[
                      \frac{45}{2}m^{-1/12}+159m^{-1/3}.
\]
If \(m\ge2^{75}\), use \(m^{1/12}>224/3\) to obtain
\begin{equation}
                    \frac3{16}+\frac{135}{448}
                                    +\frac{159}{2^{25}}<\frac12.
                                                                    \label{eq:m8-globalnumeric}
\end{equation}
This proves the stated global onset \(N\ge2^{78}\).
The margin is
\(2620327/234881024>1/100\).
In every eligible stratum \(r(N)\ge3N\), and each ordered value
pair has at most \((2M(N))^2\le144N^{1/3}\) witnesses.
The count is therefore at least \(N^{2/3}/4800\).

Two additional uniform families follow from the same inequality.
For inert-supported \(m\), use \(P=2m^{1/4}\) and
\(\tau(m)\le7m^{1/6}\).
The error after \(B\) is at most
\[
                    \frac{19}{2}m^{-1/12}
                                 +\frac{69}{2}m^{-1/3}.
\]
For \(m\ge2^{60}\), its total with \(B\) is bounded by
\begin{equation}
                  \frac3{16}+\frac{19}{64}
                                      +\frac{69}{2^{21}}<\frac12.
                                                                    \label{eq:m8-coretail}
\end{equation}
Thus all \(2^em\), \(0\le e\le3\), in this family lie in \(P+P\).
At \(m\) the two values must be in different parity classes;
at \(2m\) both are in \(C\); at \(8m\) both are in \(2C\),
and division by two gives \(4m\in C+C\).
This proves the three core conclusions above the onset.

For an odd prime \(n\), use \(E(n)\le2n^{-1/2}\),
\(M(n)\le2n^{1/4}\), \(L_0=4\), and \(P=2n^{3/8}\).
The error after \(B\) is at most \(2n^{-1/8}+7n^{-1/2}\).
For \(n\ge2^{22}\), it is dominated by
\(3/10+7/2048\), and
\begin{equation}
                         3/16+3/10+7/2048<1/2.               \label{eq:m8-prime}
\end{equation}
Every such prime lies in \(P+P\); since it is odd,
it lies in \(C+2C\). The finite mixed-core coverage below will
supply all smaller odd primes, so no separate prime-family
search is required.

\subsection{Sharper selected shells}

The improved lattice bounds are
\begin{equation}
\begin{aligned}
 S_Q(X)&:=\#\{(x,y):0<Q(x,y)\le X\}\le\tfrac83 X,\\
 S_o(X)&:=\#\{(x,y):Q(x,y)\le X,\ Q(x,y)\ {\rm odd}\}\le2X.
                                                               \end{aligned}\label{eq:m8-pointsharp}
\end{equation}
For the first, use the preceding row bound and
\(\pi<22/7\), \(7/5<\sqrt2<10/7\).
At integer \(X\ge81\) the ratio is at most
\(110/49+8/21=386/147<8/3\).
The complete point table checks \(1\le X\le80\).
For odd norm the first coordinate is odd; row integration gives
\[
 S_o(X)\le\frac{\pi X}{2\sqrt2}+(1+\sqrt2)\sqrt X+1 .
\]
At \(X\ge25\), divide by \(X\) and use
\(55/49+17/35+1/25<2\).
The point table checks \(1\le X\le24\).
Both counts vanish below one, and flooring proves the real bounds.

For odd \(m\), sieve the following selected subsets:
\begin{equation}
\begin{array}{c|c|c|c|c}
 N&\text{selected subset}&\text{proportion at least}
                                      &\mathcal L&\delta\\ \hline
 m&G_2(m)&1/2-E(m)/2&8/3&1/2\\
 2m&\text{both field norms odd}&1/2&2&0\\
 4m&\text{both field norms odd}&2/3&4/3&0
\end{array}                                                    \label{eq:m8-selected}
\end{equation}
The even subset sizes are exact. Multiplication of both components
by \(\varpi\) bijects the full shell of norm \(N/2\) with the part
of the norm-\(N\) shell having both norms even.
The odd-odd complement has size \(r(N)-r(N/2)\), namely
\(4\sigma(m)\) at \(2m\) and \(16\sigma(m)\) at \(4m\).
All selected components are nonzero.

For the first row, \eqref{eq:m8-pointsharp} and
\(r_Q(t)\le2M(N)\) bound the large-prime count by
\((32/3)M(N)N/p^2\), giving normalized coefficient
\(\mathcal L=8/3\).
For the other rows use \(S_o(N/p^2)\le2N/p^2\).
The numerator is \(8M(N)N/p^2\); division by the respective
full shells \(8\sigma(m)\) and \(24\sigma(m)\) gives \(2\) and
\(4/3\). The small-prime bound \eqref{eq:m8-small} is applied
in the full shell, not in the selected subset.
Consequently, with \(\lambda\) the third-column constant
\(1/2,1/2,2/3\), a sufficient condition in each row is
\begin{equation}
       B+E(m)(\Pi(P)+\delta)+\mathcal L M(N)T(P)<\lambda,
       \quad T(P)=\sum_{\substack{p\in\mathcal I\\p>P}}p^{-2}.
                                                               \label{eq:m8-selectedtest}
\end{equation}
This follows by subtracting the union of all bad events from the
selected subset; no Hecke stability of that subset is needed.
After sieving the rows give respectively \(C+2C,C+C,C+C\).

\subsection{The complete interval and finite certificates}

For inert-supported odd \(m\), a sharper bound is
\begin{equation}
                         E(m)<\frac{18}{5}m^{-1/3}.            \label{eq:m8-Esharp}
\end{equation}
Raise the normalized prime-power factors to the sixth power:
they are
\((a+1)^6p^{5a}/\sigma(p^a)^6\).
Primes at least \(64\) contribute at most one.
For each smaller inert prime, exponents through three suffice:
the subsequent ratio is strictly less than
\((5/4)^6/p\le(5/4)^6/5<1\).
The exact product of the finite maxima is below \((18/5)^6\).
Thus \eqref{eq:m8-Esharp} is an unrestricted bound.

For the bounded \(M\)-envelope, enumerate nonincreasing exponents
on initial segments of the smallest split primes.
Swapping exponents \(a<b\) at \(p<q\) lowers the integer cost
by \((p/q)^{b-a}\), preserving the divisor product, so no
maximizer is lost. The recursion through \(2^{63}\) has \(2970\)
states. The product of the first thirteen split primes exceeds
\(2^{63}\), and \(3^{40}>2^{63}\); these bound both its depth
and exponent range.

Set \(R_0=65536\), \(D_0=2^{64}\). For \(P<R_0\), define
\begin{equation}
 V(P)=\frac1{D_0}
       \sum_{\substack{p\in\mathcal I\\P<p\le R_0}}
                    \left\lceil D_0/p^2\right\rceil
                   +\frac1{4R_0}+\frac2{R_0^2}\ge T(P).       \label{eq:m8-V}
\end{equation}
The prime list is a complete Eratosthenes sieve; the final two
terms majorize all larger primes by the two progressions.
Thus \(\Pi(P)\) is exact and \(V(P)\) is an upward rational bound.

For \(N=fm\), \(f=1,2,4\), and \(2^k\le m<2^{k+1}\), put
\[
 d_{f,k}=M(f(2^{k+1}-1)),\qquad
 e_k=\frac{18}{5\lfloor(2^k)^{1/3}\rfloor},\qquad
 P=\min\left(R_0-1,\
          \left\lfloor\sqrt{\mathcal Ld_{f,k}/e_k}\right\rfloor\right).
\]
All of these quantities are obtained by integer and rational
operations, using squared comparisons for square roots.
The certificate verifies
\begin{equation}
 \frac3{16}+e_k(\Pi(P)+\delta)
                      +\mathcal Ld_{f,k}V(P)
                            <\lambda-\frac1{256}              \label{eq:m8-intervalcert}
\end{equation}
on every interval in the following table:
\[
\begin{array}{c|c|c|c}
 f&\text{core family}&k\text{-range}&\text{number}\\\hline
 1&C+2C&27\le k\le59&33\\
 2&C+C\text{ at }2m&26\le k\le59&34\\
 4&C+C\text{ at }4m&20\le k\le59&40
\end{array}
\]
There are \(107\) tests, with all exact inputs and fractions in
the supplement's certificate. Each row has minimum margin greater than
\(1/256\), with the exact minima recorded there.
Together with \eqref{eq:m8-coretail}, these tests cover all
inert cores above the finite ranges below.

It remains to describe that finite coverage independently of
any asymptotic statement. Put \(B_0=2^{27}\).
A complete prime sieve constructs the membership flags of
\(C\cap[1,B_0]\) by removing multiples of \(2\) and every
prime \(5,7\pmod8\). No larger prime can divide a value in this
interval. These complete flags are also authenticated by
primitive coordinate enumeration:
\(x\ge1\) odd, \(y\ge0\),
\(x^2+2y^2\le B_0\), \(\gcd(x,y)=1\).
Independent sign changes justify those coordinate restrictions.
The two full bytearrays are compared, rather than merely their
hashes.

Pack the flags as \(B_C=\sum_{n\in C,n\le B_0}2^n\), and form
\(B_{2C}\) by doubling their positions. The exact truncated unions
\[
 U_e=\bigvee_{\substack{a\le5000\\a\in C}}(B_C\ll a),
\]
\[
 U_o=\bigvee_{\substack{a\le5000\\a\in C}}(B_{2C}\ll a)
         \ \vee\
          \bigvee_{\substack{b\le5000\\b\in2C}}(B_C\ll b)
\]
have only genuine sums. There are \(699\) core anchors and
\(365\) doubled anchors.
After truncation at \(B_0\), \(U_e\) equals exactly the periodic
mask \(2,4,6\pmod8\); \(U_o\) equals exactly the odd mask with
position one removed. Thus every one of \(50331648\) even
strong targets and \(67108863\) mixed odd targets is covered,
with no locally forbidden position covered. A short anchor
has not been postulated: the union actually covers every
required bit. The certificate programs reconstruct these arrays
and compare the complete target masks.

\subsection{Completion by descent}

Suppose that a least eligible exception to \(C+C\) exists.
Its dyadic valuation is one or two. A split prime factor \(q\)
can be removed: the quotient is a smaller eligible even target
at least two, and multiplication by \(q\) lifts a representation.
Thus the least exception is \(2m\) or \(4m\) with odd
inert-supported \(m\). The finite coverage, the corresponding
interval row in \eqref{eq:m8-intervalcert}, and
\eqref{eq:m8-coretail} cover every such \(m\), a contradiction.

For \(C+2C\), a least missing odd \(N\ge3\) with a split prime
factor either is a single split prime, or descends to a smaller
odd target at least three. The prime boundary is covered by
\eqref{eq:m8-prime} above \(2^{22}\) and by the finite mixed
coverage below that bound. With no split factor, \(N\) is
inert-supported and is covered by the finite computation, its
\(33\) interval tests, and the infinite tail.
This proves both strong core identities. Their local exclusions
and \eqref{eq:m8-union} prove the full primitive identity.
The explicit count was already obtained from
\eqref{eq:m8-globalnumeric}, completing
Theorem~\ref{thm:minus8-exact}.

\section{The exact sumset at discriminant -11}\label{sec:minus11}

Put $Q(x,y)=x^2+xy+3y^2$, and let $C$ contain one and the positive
integers supported on primes with $(p/11)=1$.  Write $P$ for the
positive primitive values of $Q$.

\begin{theorem}\label{thm:minus11}
One has the exact identities
\[
 C+C=\{n\ge2:2\mid n,\ 11\nmid n\},\qquad
 P+P=\{N\ge2:2\mid N,\ 121\nmid N\}.
\]
\end{theorem}

The field ring $R=\Z[\omega]$, $\omega=(1+\sqrt{-11})/2$, has class
number one.  Indeed the Minkowski bound
$(2/\pi)\sqrt{11}<3$ leaves only norms one and two, while two is
inert; see \cite[Theorem~4.3]{MilneANT}.  Primitive ideal factorization
therefore gives
\begin{equation}\label{eq:11-primitive}
                             P=C\mathbin{\dot\cup}11C.
\end{equation}
An inert prime dividing a norm divides both coordinates; at the
ramified prime a primitive norm has valuation at most one.  Conversely,
orienting an entire split prime power to a single principal prime ideal,
and optionally multiplying by $\sqrt{-11}$, produces every value in
\eqref{eq:11-primitive}.  In particular all these values are odd.
Modulo eleven, $4Q=(2x+y)^2$, and $-1$ is a nonsquare.  Thus a sum
of two primitive values divisible by eleven uses two ramified values;
it is not divisible by $121$.  Multiplication by $\sqrt{-11}$ has
coordinate matrix
\[
 \begin{pmatrix}-1&-6\\2&1\end{pmatrix},\qquad M^2=-11I,
 \qquad Q(Mv)=11Q(v).
\]
It carries primitive eleven-unit values to primitive values of eleven
times their norm.  Consequently the first identity in the theorem
implies the second, by writing $N=11^e n$, $e\in\{0,1\}$.

\subsection{Shells and the filtered Hecke quotient}

Take $B=(-11,-1)_\Q$ and $O=R\oplus Rj$, with $j^2=-1$ and
$ja=\bar a j$.  The algebra has discriminant eleven, and this is a
maximal order \cite[Theorem~15.5.5 and Example~15.5.7]{Voight}.
Its norm is $F=Q\oplus Q$, and its units are $\{1,-1,j,-j\}$.
Write $\sigma(t)=0$ and $T_t=0$ for nonintegral positive indices.
The exact shell formula is
\begin{equation}\label{eq:11-theta}
 r_F(m)=\frac{12}{5}\{\sigma(m)-11\sigma(m/11)\}
                         +\frac85 a_m,
 \qquad
 \sum_{m\ge1}a_mq^m=\eta(\tau)^2\eta(11\tau)^2.
\end{equation}
For completeness, the rank-four theta series has weight two, level
eleven and trivial character.  The Eisenstein series
$(11E_2(11\tau)-E_2(\tau))/10$ is holomorphic at every cusp: it is
one tenth of the logarithmic derivative of the modular function
$\Delta(11\tau)/\Delta(\tau)$, whose cusp expansion is $q_c^vU(q_c)$
with $U(0)\ne0$.  The eta-product is the normalized weight-two newform
of level eleven \cite[Theorem~1, level-eleven row]{MartinOno}.
After multiplying the claimed identity by five, both sides have
integral coefficients.  Their coefficients through degree two agree:
the theta coefficients are $(1,4,4)$ and the cusp coefficients
$(0,1,-2)$.  The Sturm bound is
$2[\mathrm{SL}_2(\Z):\Gamma_0(11)]/12=2$.
Sturm's theorem applied modulo every prime proves equality
\cite[Theorem~1]{Sturm}.  Independent lattice enumeration and
eta-product multiplication verify this complete coefficient list.

For an even $n=2^t m$ with $m$ odd and $11\nmid n$, let $G(n)$
count shell points with both field norms odd.  Since $R/2R=\F_4$,
an even field norm has both coordinates even; hence
\[
 G(n)=r_F(n)-r_F(n/4),\qquad
 S(n)=\sigma(n)-\sigma(n/4)=3\cdot2^{t-1}\sigma(m)\ge\tfrac32 n.
\]
Put
\begin{equation}\label{eq:11-E}
 \mathcal D(n)=\tau(m)\sqrt m\,2^{t/2}\frac{t+3}{2},\qquad
 E=\frac{2\mathcal D(n)}{3S(n)}.
\end{equation}
The filtered cusp coefficient satisfies
$|a_n-a_{n/4}|\le\mathcal D(n)$.  Indeed the normalized roots at two
have product one, and
\[
 a_{2^t}-a_{2^{t-2}}=
 2^{t/2}\left(u^t+v^t+\frac12\sum_{j=1}^{t-1}u^jv^{t-j}\right),
 \qquad |u|=|v|=1.
\]
For $t=1$ the interior sum is empty.  Multiplicativity proves
\begin{equation}\label{eq:11-G}
                       G(n)\ge\frac{12}{5}S(n)(1-E).
\end{equation}
Moreover $\sigma(m)\ge\tau(m)\sqrt m$ by the arithmetic--geometric
mean inequality at each prime power.  Therefore
$E\le2(t+3)/(9\,2^{t/2})\le4\sqrt2/9<1$.
All estimates in this subsection require the reduced target
$11\nmid n$; the ramified factor is restored only after obtaining
value pairs.

For clarity, we retain all quaternionic ideal classes.  Their
projective unit mass is $(11-1)/12=5/6$
\cite[Theorem~25.1.1]{Voight}.  The principal class has projective
stabilizer size two, so its probability is
\begin{equation}\label{eq:11-mass}
                            w=\frac{1/2}{5/6}=\frac35.
\end{equation}
At an odd inert prime $p\ge7$, impose the projective reduction kernel
with quotient $G_p=\mathrm{PGL}_2(\F_p)$.  At eleven use the radical
quotient $G_{11}=\F_{121}^\times/\F_{11}^\times$, of order twelve.
Every projective unit stabilizer injects into these groups: a
noncentral norm-one unit has integral trace $-1,0,1$, whereas scalar
reduction would force $p$ to divide its trace discriminant $-3$ or
$-4$.  Thus the fine quotients have uniform point measure, principal
fiber probability $w$, and, at eleven, ten points with six in the
principal fiber.

For a function $h$ supported on that fiber, the all-ideal correspondence
at its base point $x_0$ has the normalization
\begin{equation}\label{eq:11-return}
 (T_mh)(x_0)=\frac14
      \sum_{\substack{\alpha\in O\\\operatorname{nrd}\alpha=m}}
                                  h(\rho_p(\alpha)).
\end{equation}
Each principal-return ideal has four generators.  Principalization
initially uses $\alpha^{-1}$, but projectively this is $\bar\alpha$,
and conjugation permutes the shell.

There are exactly two global norm characters at these fine levels:
$1$ and the quadratic residue character $\psi_p$.  Away from the
auxiliary prime the maximal units have all unit norms; at that prime
the kernel has square residue norms, central scalars have square norms,
and rational reduced norms give all positive rationals
\cite[Main Theorem~14.7.4]{Voight}.  The resulting norm quotient has
order two.  Lemma~\ref{lem:hecke-transfer} therefore bounds the
complementary spectrum.  For $D_n=T_n-T_{n/4}$, the constant and
character eigenvalues are $S(n)$ and $(n/p)S(n)$, and its complementary
norm is at most $\mathcal D(n)$, by the same cancellation of roots
used above.  No operator is used at an auxiliary level prime dividing
its index.

\subsection{The local sieve and its positive margin}

Let $\mathcal I=\{p\text{ odd prime}:(p/11)=-1\}$, and write
$b_p(n)$ for the odd-shell points with at least one field component
norm divisible by $p$.  If $p\nmid n$, the nonsplit torus normalizer
$H_p\subset G_p$ has order $2(p+1)$, contains the principal projective
unit group, and describes exactly the invertible quaternions having
one zero field component.  Put $\mu_p=2/(p(p-1))$ and
$h=\mathbf1_{\Gamma_0\backslash H_p}$.  Its mean is $\nu=w\mu_p$;
its quadratic-character mean is zero because the torus norm is onto.
Right-$H_p$ invariance gives
$(D_nh)(x_0)=\langle h,D_nh\rangle_\pi/\nu$, where $\pi$ is the
all-ideal invariant probability measure. This is the orbit identity of
Proposition~\ref{prop:orbit-averaging}, with orbit measure $\nu=w\mu_p$.
Its nonconstant squared norm is $\nu(1-\nu)$, so
\begin{equation}\label{eq:11-inert-small}
 \frac{b_p(n)}{G(n)}\le\frac{\mu_p+(5/2)E}{1-E}.
\end{equation}
If $p\mid n$, anisotropy forces both components divisible by $p$
as soon as one is.  The count is zero unless $p^2\mid n$, and
otherwise is $G(n/p^2)$.  Since
$S(n/p^2)\le S(n)/p^2$ and $\mathcal D(n/p^2)\le\mathcal D(n)/p$,
its ratio is at most $(p^{-2}+E/p)/(1-E)$, which is bounded by
\eqref{eq:11-inert-small}.  This covers arbitrary target valuations.

At eleven the two field-component axes project to the single base
point in the principal fiber.  Its indicator has mean $1/10$ and
projection coefficient $1/10$ on both $1$ and $\psi_{11}$; the
complementary squared norm is $2/25$.  Evaluation at a point of
probability $1/10$ gives
\begin{equation}\label{eq:11-ramified-small}
 \frac{b_{11}(n)}{G(n)}\le\frac{1/3+2E}{1-E}.
\end{equation}

Set
\[
 \begin{gathered}
 M(X)=\max_{1\le v\le X}
       \prod_{\substack{q\mid v\\(q/11)=1}}(v_q(v)+1),\qquad
 B_0=\sum_{p\in\mathcal I}\mu_p,\\
 \Pi(P_0)=\#\{p\in\mathcal I:p\le P_0\},\qquad
 T(P_0)=\sum_{\substack{p\in\mathcal I\\p>P_0}}p^{-2}.
 \end{gathered}
\]
Ideal factorization gives $r_Q(v)\le2M(X)$ for $1\le v\le X$.
We also need the lattice bound
\begin{equation}\label{eq:11-lattice}
 \#\{(x,y)\in\Z^2:0<Q(x,y)\le X\}\le\frac{12}{5}X.
\end{equation}
For $g(y)=\sqrt{\max(X-11y^2/4,0)}$, each integer row contains
at most $2g(y)+1$ points.  Integrating the decreasing rows and
removing the origin gives
\[
 S_Q(X)\le\frac{2\pi}{\sqrt{11}}X+
                    (2+4/\sqrt{11})\sqrt X.
\]
For integers $X\ge49$, use $\pi<22/7$, $\sqrt{11}>33/10$ and
$\sqrt X\ge7$; the resulting ratio is at most
$440/231+106/231=26/11<12/5$.
Exact lattice enumeration checks $5S_Q(j)\le12j$ for $1\le j\le48$;
for real $X$ apply the integer bound at $\lfloor X\rfloor$.

Both odd-shell components are nonzero.  Divisibility of one of their
norms by an inert $p$ forces that component to be $p$ times a nonzero
vector.  Bound its choices by \eqref{eq:11-lattice}, the other
component's choices by $2M(n)$, and count both orientations.  This gives
$b_p(n)\le(48/5)M(n)n/p^2$.
Combining this large-prime estimate with
\eqref{eq:11-G}, \eqref{eq:11-inert-small} and
\eqref{eq:11-ramified-small}, a sufficient condition for a point
whose two norms lie in $C$ is
\begin{equation}\label{eq:11-positive}
 B_0+\frac83 M(n)T(P_0)
                   +E\left(3+\frac52\Pi(P_0)\right)<\frac23.
\end{equation}
Indeed the number remaining is at least $(12/5)S(n)$ times the
positive difference.  This counts values in $C$; their initial
coordinate witnesses need not be primitive at split primes, because
\eqref{eq:11-primitive} supplies primitive witnesses of the same values.

Odd inert primes occupy the five classes $7,13,17,19,21\pmod{22}$.
Counting these progressions and integrating $x^{-2}$ gives
\begin{equation}\label{eq:11-prime-tails}
 \Pi(P_0)\le\frac5{22}P_0+\frac32,\qquad
 T(P_0)\le\frac5{22P_0}+\frac5{P_0^2},\qquad B_0<\frac9{100}.
\end{equation}
For the last bound sum the actual inert primes through sixty-four,
and majorize each remaining progression starting at
$65,73,79,83,85$ by $a^{-2}+(22a)^{-1}$, using
$\mu_p\le(7/3)p^{-2}$ for $p\ge7$.  These are rational inequalities.

For every $X\ge1$ one has $M(X)\le7X^{1/6}$.
To certify this unrestricted bound, maximize $(a+1)^6/p^a$ over the
split primes $p<64$ and $0\le a\le10$.  Their rational product is
less than $7^6$.  Larger exponents cannot improve it, since
$12^6<2\cdot11^6$ and successive ratios decrease.  For $p\ge64$,
$a+1\le2^a$ makes every factor at most one.

For an even integer $n=2^t m$ supported on inert primes, the sharper
bound
\begin{equation}\label{eq:11-sharp-E}
                         E<\frac{11}{4}n^{-1/3}
\end{equation}
is also an exact Euler certificate.  In fact
\[
 E n^{1/3}=\frac{2(t+3)}9\,2^{-t/6}
   \prod_{p^a\parallel m}\frac{(a+1)p^{5a/6}}{\sigma(p^a)}.
\]
The dyadic factor is at most one, with maximum at $t=6$:
$9^6>2\cdot8^6$ and $10^6<2\cdot9^6$ bracket the change of the
successive ratios.  For odd inert $p\ge64$ the sixth power is at
most $(a+1)^6/p^a\le1$.  For $p<64$ the successive sixth-power
ratio for $a\ge2$ is less than $(4/3)^6/p<1$.  Thus only exponents
zero, one and two at $7,13,17,19,29,41,43,61$ occur in the finite
maximum. Its exact product, recorded under
\texttt{sharp\_core\_bounds} in the supplement's \(-11\) receipt,
is less than \((11/4)^6\).
Taking $P_0=n^{1/4}$ in \eqref{eq:11-positive} and using
\eqref{eq:11-prime-tails}, the left side is bounded by
\[
 \frac9{100}+\frac{3065}{528}n^{-1/12}
                         +\frac{5371}{48}n^{-1/3}.
\]
For $n\ge2^{60}$ this is less than
$9/100+3065/(528\cdot32)+5371/(48\cdot2^{20})<2/3$.
Thus every such inert core belongs to $C+C$.

\subsection{Thirty-five intervals and the finite certificate}

The remaining analytic range is covered without enumerating its
individual targets.  The function $M(X)$ is exactly computable:
remove nonsplit factors, then assign nonincreasing positive exponents
to the smallest split primes.  Swapping exponents $a<b$ at $p<q$
preserves the divisor product and reduces the integer by
$(p/q)^{b-a}$.  Hence enumerating initial split-prime prefixes with
nonincreasing exponents exhausts the maxima.  The first twelve split
primes have product greater than $2^{61}$, and $3^{41}>2^{61}$;
these inequalities certify the finite prime and exponent limits.

For $k=25,\ldots,59$ put
\[
 L_k=2^k,\quad U_k=2^{k+1}-1,\quad d_k=M(U_k),\quad
 e_k=\frac{11}{4\lfloor\sqrt[3]{L_k}\rfloor},\qquad
 P_k=\left\lfloor\sqrt{\frac{16d_k}{15e_k}}\right\rfloor.
\]
For an inert core in this interval, $M(n)\le d_k$ and $E\le e_k$.
Sieve the primes through $R_0=65536$ exactly and set $D_0=2^{64}$,
\[
 A_k=\#\{p\in\mathcal I:p\le P_k\},\quad
 V_k=\frac1{D_0}\sum_{\substack{p\in\mathcal I\\P_k<p\le R_0}}
                   \left\lceil\frac{D_0}{p^2}\right\rceil
                  +\frac5{22R_0}+\frac5{R_0^2}.
\]
All $P_k<R_0$, so $A_k=\Pi(P_k)$ and $V_k\ge T(P_k)$.
The supplied integer/rational certificate checks all thirty-five
inequalities
\begin{equation}\label{eq:11-bins}
 \frac9{100}+\frac83d_kV_k+e_k\left(3+\frac52 A_k\right)
                         <\frac23-\frac1{1024}.
\end{equation}
Thus \eqref{eq:11-positive} covers every inert core in
$[2^{25},2^{60})$, and the infinite estimate covers the rest.

Finally construct the exact flags of $C\cap[1,2^{25}]$ by removing
multiples of every forbidden prime, including two and eleven.
Let $B_C$ be the packed integer whose bit $j$ is this membership flag.
The finite certificate computes
\[
             \bigvee_{\substack{a\le5000\\a\in C}}(B_C\ll a),
\]
using $774$ short summands, and verifies that after truncation through
$2^{25}$ it contains every eligible even eleven-unit target bit.
There are exactly
$2^{24}-\lfloor2^{25}/22\rfloor=15252015$ such bits.
Every set bit has genuine positive summands.  Complete independent
coordinate/gcd enumeration authenticates all membership flags through
$2^{25}$: simultaneous sign reversal permits $y\ge0$, reflection
$x\mapsto-x-y$ permits $2x+y\ge0$, and
$4Q=(2x+y)^2+11y^2$ gives exhaustive integer bounds.
Only positive odd values with $11\nmid Q(x,y)$ are retained after
the gcd test; this excludes the ramified part $11C$ of $P$.
The full bytearrays are compared before hashing.

A least even eleven-unit exception to $C+C$, if it existed, would
exceed $2^{25}$.  A split prime factor $q$ would leave the smaller
eligible even target $n/q\ge2$, whose representation lifts on
multiplication by $q$.  The least exception is therefore supported
on inert primes, a case excluded by \eqref{eq:11-bins} and the
infinite bound.  Conversely $C+C$ has only even targets, and no
multiple of eleven because $-1$ is nonsquare.  This proves the first
identity in Theorem~\ref{thm:minus11}; the ramified reduction proves
the second.

\paragraph{AI assistance and review.}
ChatGPT (OpenAI) assisted with mathematical arguments, literature checks,
exposition, proof review and verification code.

\appendix
\section{Finite certificates and their verification}\label{app:verifier}

The verification programs, exact rational certificates and replay
instructions are in the
\href{https://raw.githubusercontent.com/royvanrijn/jacobian-research/b854dddcda88fd9c733d18e14a8ff5ae4a0b25b8/unpublished/eisenstein-restricted-prime-sums/source.zip}{frozen certificate supplement}
(GitHub commit \texttt{b854dddcda88}), under \texttt{certificates/}.
The archive also retains the sources of that edition; its certificate
files apply to this article. The separate TeX sources compile without
executing verification code. Table~\ref{tab:exact-coverage} gives the
complete finite domains and the interval and descent arguments joining
them to the infinite ranges.

\paragraph{Membership and coverage.}
The prime sieve deletes every multiple of a forbidden prime.
For the Eisenstein indexing \(6j+1\), any inert factor has another
inert factor counted with multiplicity, so one is below the square
root; primes below \(10000\) suffice in the stated domain.
The other three discriminants use the complete prime sieves specified
in their sections.

If \(B_C\) is the packed membership array, the unions of shifts
\(B_C\ll a\), with the indicated ramified dilation in a mixed family,
contain only genuine positive sums. Comparing the full truncated union
with the predicted target mask proves coverage of every eligible
integer and exclusion of every forbidden one. For a listed exception,
testing every possible summand up to half the target proves
nonrepresentation. The exact programs reconstruct these arrays and
target comparisons, not merely their hashes.

Independent coordinate enumeration authenticates the full membership
arrays at the certificate bounds. At \(-7,-11\), use
\(4Q=(2x+y)^2+|d|y^2\), sign reversal and \(x\mapsto-x-y\)
to restrict to \(y\ge0,\ 2x+y\ge0\), with integer square-root limits.
At \(-8\), independent sign changes restrict to the first quadrant.
Apply the coordinate gcd test throughout. At \(-11\), retain only
positive odd norms with \(11\nmid Q(x,y)\), thereby authenticating
\(C\), rather than \(P=C\mathbin{\dot\cup}11C\).
The full bytearrays are compared; deleting a unit, inserting a
forbidden prime power or corrupting a target mask must be rejected.

\paragraph{Exact arithmetic and completeness.}
Divisor maxima are exhausted by nonincreasing exponents on the
smallest eligible primes, with the explicit prime and exponent limits
proved in each section. Omitted Euler factors are at most one.
Rational rounding and arithmetic-progression tails bound the prime
sums. Integer comparisons after clearing positive denominators then
certify every target in each interval. The interval endpoints meet
the finite scans and infinite estimates; descent exhausts the
remaining targets.
In particular the three rows of \eqref{eq:m8-intervalcert} have
minimum margin greater than \(1/256\). Their exact minima are recorded
in \texttt{primitive\_norm\_minus8\_checks.json}, under
\texttt{interval\_certificate}, together with all \(107\) inequalities.

\paragraph{Receipt conventions.}
The supplement's four sumset verifiers and coordinate authenticator
produce the corresponding JSON receipts; the theta, Euler and local
checks are included there too. Membership arrays are ordered zero-one
bytes indexed by the integer, or by \(j\) for \(6j+1\).
Packed bit \(n\) is the coefficient of \(2^n\).
Eisenstein witness digests use the least short index at increasing
target indices, encoded as signed little-endian \(32\)-bit integers.
The ordinary and mixed arrays have their respective domain lengths.
The expected membership and witness digests are in
\texttt{binary\_certificates\_receipt.json}; the other families'
digests and rational margins are in their named JSON receipts.
The standalone verifiers use integer arithmetic and Python's standard
library; their assertions reject optimized execution.
Hashes identify the supplied bytes; the membership, interval and
descent arguments above establish their mathematical role.

\section{Orbit averaging and a sieve criterion}\label{sec:orbit-criterion}
The two elementary estimates below isolate the averaging and
small/large-prime split used in the local sieves.

\begin{proposition}\label{prop:orbit-averaging}
Let a finite group $G$ act on the right on a finite set $Y$ equipped
with a $G$-invariant probability measure $\pi$. Let $K\le G$, and let
$\Omega=y_0K$ be a $K$-orbit of positive measure. On $L^2(Y,\pi)$ put
$f=1_\Omega$ and $\mu=\pi(\Omega)$. Suppose $T$ is self-adjoint,
commutes with the $G$-action, and satisfies $T1=d1$ with $d>0$.
Let $E\subset L^2(Y,\pi)$ be a subspace such that
\[
\|Tv\|\le\Lambda\|v\|\quad(v\in E^\perp),\qquad
f-\mu1\in E^\perp,
\]
where $\Lambda\ge0$. Then
\[
\left|\frac{(Tf)(y_0)}d-\mu\right|
\le\frac\Lambda d(1-\mu).
\]
In particular, the same right side bounds the upper deviation.
\end{proposition}
\begin{proof}
Right-\(K\) invariance makes \(Tf\) constant on \(\Omega\).
Writing \(f=\mu1+h\), one has \(h\perp1\),
\(\|h\|_\pi^2=\mu(1-\mu)\), and
\[
 (Tf)(y_0)=\frac{\langle f,Tf\rangle_\pi}{\mu}
          =d\mu+\frac{\langle h,Th\rangle_\pi}{\mu}.
\]
Self-adjointness and \(T1=d1\) remove the cross terms; the spectral
hypothesis bounds the last numerator in absolute value by
\(\Lambda\mu(1-\mu)\).
\end{proof}
Only transitivity on \(\Omega\) is used. At \(-11\), its measure is
\(\mu=(3/5)\mu_p\); Section~\ref{sec:minus11} checks the norm-character
orthogonality and the separate ramified contribution.

\begin{proposition}\label{prop:arithmetic-criterion}
For each admissible positive integer $n\ge n_0$, let $\mathcal R_n$ be a finite
set of $R(n)>0$ candidate representations. Let $E_n$ be an exceptional
bad subset, and $B_{p,n}$ bad subsets indexed by a fixed set $\mathcal S$
of primes. Every representation outside
$E_n\cup\bigcup_{p\in\mathcal S}B_{p,n}$ is assumed to be good.
Suppose, uniformly in the admissible targets and primes, that
\[
\frac{|E_n|}{R(n)}\le\rho+\eta(n),\qquad
\frac{|B_{p,n}|}{R(n)}\le\mu_p+C_1n^{\delta-1/2},\qquad
\frac{|B_{p,n}|}{R(n)}\le C_2n^\delta p^{-2},
\]
where $C_1,C_2,\rho,\mu_p,\eta(n)\ge0$, $\delta<1/4$,
$\eta(n)\to0$, and
\[
\sum_{p\in\mathcal S}\mu_p\le M<\infty,\qquad \rho+M<1.
\]
Assume also, for every real $P\ge P_0>0$, that
\[
\#\{p\in\mathcal S:p\le P\}\le\alpha P+\beta,\qquad
\sum_{\substack{p\in\mathcal S\\p>P}}p^{-2}
\le\frac\gamma P+\frac\zeta{P^2},
\]
with nonnegative constants. For fixed $t>0$, put
\[
L_1=\alpha tC_1+\frac{\gamma C_2}{t},\qquad
L_2=\beta C_1+\frac{\zeta C_2}{t^2}.
\]
Every admissible $n\ge\max\{n_0,(P_0/t)^4\}$ satisfying
\[
\eta(n)+L_1n^{\delta-1/4}+L_2n^{\delta-1/2}<1-\rho-M
\]
has a good representation. In particular, every sufficiently large
admissible target does.

If the constants are effectively known and $\eta$ has an effective
modulus $N_\eta(u)$, meaning $\eta(n)\le u$ for all admissible
$n\ge N_\eta(u)$, put $\Delta=1-\rho-M$, $a=1/4-\delta$ and
$b=1/2-\delta$. An explicit sufficient cutoff is
\[
\max\left\{n_0,(P_0/t)^4,N_\eta(\Delta/4),
 (4L_1/\Delta)^{1/a},(4L_2/\Delta)^{1/b}\right\}.
\]
\end{proposition}
\begin{proof}
Split at \(P=t n^{1/4}\), using the first local bound below \(P\)
and the second above it. The convergent union bound is
\[
 \frac{|E_n|+\sum_p|B_{p,n}|}{R(n)}
 \le\rho+M+\eta(n)+L_1n^{\delta-1/4}+L_2n^{\delta-1/2}.
\]
A value below one gives a good representation. Both powers tend to
zero, and at the effective cutoff each of the three error terms
is at most \(\Delta/4\).
\end{proof}
The prime-count hypotheses always admit the crude choices
$\alpha=\gamma=\zeta=1$, $\beta=0$, $P_0=1$, by comparison with integers
and a decreasing integral. Arithmetic residue information improves these
constants. When \(\alpha C_1,\gamma C_2>0\), the choice
\(t=\sqrt{\gamma C_2/(\alpha C_1)}\) minimizes \(L_1\), though
not necessarily the complete cutoff.
The mixed Eisenstein application uses $\delta=1/5$, $\rho=1/3$,
$\eta(n)=2/(3\sqrt n)$, $C_1=9/4$, $C_2=15/2$, $M=3/20$ and
$(\alpha,\beta,\gamma,\zeta)=(2/15,17/15,2/15,8/5)$.
Section~\ref{sec:infinite} uses $t=2$ and the sharper direct inequality
there to obtain $10^8$.

\section{The remaining balanced exception question}\label{sec:balanced}
The complete Eisenstein finite scan also tests
$n/3\le a,b\le2n/3$ in the ordinary family $\AA+\AA$.
For $2\le n<10^8$, $n\equiv2\pmod6$, its only failures are $8$ and $44$.
This suggests the exact classification
\[
 \{n\ge2:\exists a,b\in\AA,\ n=a+b,\ n/3\le a,b\le2n/3\}
       =\{n>0:n\equiv2\pmod6\}\setminus\{8,44\},
\]
where the left side is interpreted target by target.
The finite scan alone does not prove that these are the only failures.
Even an eventual balanced theorem needs an effective onset and a
complete certificate meeting that onset to settle this exact question.

\end{document}